\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.15in,top=1in,bottom=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx,microtype,enumitem,needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Spatial Memory and Global Attraction in Complex-Balanced Reaction Networks with Immobile Species}}
\hypersetup{pdfauthor={},pdfcreator={},pdfproducer={}}
\author{}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\newtheorem{remark}[thm]{Remark}
\newcommand{\cond}[1]{\mbox{\normalfont(#1)}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf1}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\dd}{\,d\mu}
\newcommand{\pr}{\operatorname{proj}}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\dist}{\operatorname{dist}}
\setlist{nosep,leftmargin=1.6em}
\begin{document}
\begin{center}
{\LARGE\bfseries Spatial Memory and Global Attraction in\\[3pt]
Complex-Balanced Reaction Networks\\[3pt]
with Immobile Species\par}
\medskip
20 December 2026
\end{center}
\begin{abstract}
The spatial global attractor problem (AIM 484) asks whether, when all species diffuse, complex balance forces convergence to the positive equilibrium even in a class with boundary equilibria. We show that convergence can fail when some species are immobile. In a reversible six-species system with constant positive rates and smooth initial concentrations bounded away from zero, the only mobile species dies out. The entire solution converges uniformly to a boundary equilibrium. A conserved difference between two immobile concentrations determines how long each site continues to absorb the mobile species.

For general networks we give a finite linear test for whether a prescribed spatial pattern of missing species can share all local and global conserved quantities with a positive state. If conservation excludes every such pattern, attraction is uniform over bounded families in a fixed class containing a positive equilibrium. When reaction regions shrink, new conservation laws can emerge. Under uniform control of the volume where active species are scarce at late times, uniform attraction is equivalent to asymptotic agreement between initial states and targets on these emerging laws.

How fast is recovery when attraction holds? On positive concentration boxes, a local test on immobile species and a matrix on mobile species characterize uniform entropy dissipation. On an interval with fixed catalyst coverage and at most $N$ patches, the optimal layout for the worst initial profile centers $N$ identical patches in $N$ equal cells. If instead we fix the profile and allow coverage to shrink, the worst error over layouts can decay algebraically even though each layout gives exponential decay. For linearized detailed-balanced reactions with all perturbed species diffusing and zero initial mean in each component, the decay order lies between one and the number of distinct diffusivities unless heat flow alone preserves local balance. A quadratic reaction can break this cancellation.
\end{abstract}

\section{Introduction}
A molecule that diffuses can visit many reaction sites. An immobile partner carries a different history at each site. Can the mobile pool keep every site supplied indefinitely, or can those local histories together exhaust the pool?

At a complex-balanced equilibrium, incoming and outgoing fluxes agree at each complex, that is, each combination of species on either side of a reaction. The spatial global attraction problem in \emph{AIM --- Open Applied Problems}\footnote{\href{https://github.com/MColbrook/AIM/blob/24edaadc6bb272737d8da0745c662c992db07b22/problems/484-complex-balanced-pde-global-attractor.md}{Global attraction for complex-balanced reaction--diffusion with boundary equilibria}, entry 484, revision \texttt{24edaad}.} asks whether, with all species diffusing, positive solutions converge to the positive equilibrium even when their class contains boundary equilibria.

In Theorem~\ref{six}, two immobile species conserve $D-E=\epsilon a(x)$ at each site. For large $T=1+t$, the band $T^{-1/2}\le a(x)\le 2T^{-1/2}$ has volume at least $\rho T^{-1/4}$ and $C/\epsilon\ge k_1T^{-3/4}$ there. Thus the mean of the scaled catalyst $C/\epsilon$ is at least $\rho k_1/T$, whose time integral diverges. Diffusion feeds mobile $B$ into this band, where $C$ catalyzes its conversion to immobile $Y$. Bounding the return flux then gives uniform extinction of $B$.

We call information about the initial state that persists locally \emph{spatial memory}. Both $D$ and $E$ start uniformly positive, yet their difference can be arbitrarily small.

Without a local conservation law, do constant positive rates and initial concentrations bounded away from zero guarantee persistence? This remains open. We begin with an example in which the mobile species recover even though an immobile catalyst retains its initial support.

\paragraph{Guide to the results.}
Section~\ref{active} identifies the compatible equilibrium and gives two tests for activation. Section~\ref{emerging} asks when one waiting time suffices for a family of initial states. Under late lower-tail control, the answer depends on the conservation laws that emerge as reaction regions shrink (Theorem~\ref{charges}). Under activation, Section~\ref{boundary} reduces late control to persistence of the mobile means. It then tests which losses conservation permits and constructs two extinction examples.

Section~\ref{transfer} gives persistence criteria for transfers and for more general reaction fields, then derives decay estimates from graph cuts and a pair of linear tests. Sections~\ref{placement} and~\ref{projection} ask two questions about catalyst placement. At fixed coverage, which layout best protects against the worst initial profile? If we fix the profile instead, how slowly can the error decay as the reaction region shrinks?

\paragraph{Analytical inputs.}
Our proofs do not use the fully diffusive result for seeded finite-entropy solutions \cite{all}. The measurable-rate permanence theorem \cite{permanence,affine} enters through Lemma~\ref{restart} in Theorem~\ref{reduce} and Corollaries~\ref{test}--\ref{law}. Neither the spatial siphon test nor the extinction examples require it. Appendices~\ref{checks} and~\ref{scope} describe the numerical checks and the Lean proofs.

\subsection*{Local memory and mobile recovery}

Let $\Omega$ be a smooth bounded connected domain with reflecting boundary. Normalize its volume to $\mu(\Omega)=1$ and write $\av f=\int_\Omega f\dd$. Write $u_i(t,x)$ for the concentration of species $i$ and $\ind_G$ for the indicator of a set $G$.

Consider bounded nonnegative mass-action evolution with reflecting diffusion for the mobile species and no transport for the others. Let $S$ be a set of immobile species such that any reaction producing a member also requires a member. This is a purely immobile siphon.

\begin{thm}[Local memory and mobile recovery]\label{memorylaw}
The support of $\sum_{i\in S}u_i$ is invariant up to null sets. Independently, let $v$ denote the mobile deviations from a fixed constant vector, and suppose the mobile reaction term $R_M$ satisfies for some positive diagonal matrix $W$
\[
 v^\top W R_M\le-\alpha\ind_G |v|^2
\]
with $\alpha>0$ on a fixed set $G$ of positive volume. Then the mobile deviations decay exponentially in $L^2$, with constants uniform for common bounds on $W,W^{-1}$, a common domain and positive lower bounds on diffusivity, $\alpha$ and $\mu(G)$. Hence if two different supports of the immobile species meet this same recovery test for the same target, their difference cannot be recovered from the limiting mobile measurements.
\end{thm}
\begin{proof}
Because concentrations remain bounded and nonnegative, both production and loss of the siphon total are bounded by a constant times that total. Scalar comparison in both directions proves the support assertion.

For the second claim, the reaction estimate controls the deviations on $G$. Diffusion controls their variation across the domain. To combine the bounds, put $g=\mu(G)$ and let $C_P$ be the Neumann Poincaré constant. Integrate $\bar f^2\le2(f-\bar f)^2+2f^2$ over $G$, where $\bar f=\av f$. Neumann Poincar\'e gives
\begin{equation}\label{obs}
 \norm f_2^2\le(1+2/g)C_P\norm{\nabla f}_2^2+(2/g)\int_G f^2\dd .
\end{equation}
Differentiate $\int v^\top Wv\dd/2$ and integrate the diffusion terms by parts. The resulting dissipation controls $\sum_i\|\nabla v_i\|_2^2$ and $\int_G |v|^2\dd$. By \eqref{obs} applied to each component, it therefore controls the full energy, giving exponential decay.
\end{proof}
This principle requires a quantitative dissipation inequality. An immobile seed with no positive lower bound does not alone prescribe any particular rate. The following example shows how slowly the unobserved coordinates can recover even with a fixed mobile estimate.
\Needspace{9\baselineskip}
\subsection*{A catalyst that preserves its initial support}
In the cycle
$C\to C+A\to C+B\to C$, each reaction uses the catalyst $C$ and returns it unchanged. The pair $C\rightleftharpoons2C$ allows the catalyst to grow where it is already present. Give the cycle a common rate $k>0$ and the pair a common rate $\gamma>0$. Only $A$ and $B$ diffuse. Their concentrations $a,b$ and the catalyst concentration $c$ satisfy
\[
 a_t=d_A\Delta a+kc(1-a),\qquad
 b_t=d_B\Delta b+kc(a-b),\qquad c_t=\gamma c(1-c),
\]
with $d_A,d_B>0$. The unit cube is invariant because the reaction field points inward or is tangent on each face.
\begin{example}[A persistent pattern and fast outputs]\label{core}
Assume $(a_0,b_0,c_0)\in[0,1]^3$ almost everywhere. Let the initial catalyst occupy $E=\{c_0>0\}$ with $0<\mu(E)<1$ and suppose it has a core $G\subset E$ of measure $0<g<\mu(E)$ on which $c_0\ge c_*>0$, $c_*\le1$. Then $c\to\ind_E$ almost everywhere and in every finite $L^p$. Both mobile fields approach one exponentially in $L^2$ and $L^\infty$, uniformly for common positive lower bounds on $g,c_*$. Yet for every proposed rate $R(t)>0$ tending to zero, there is a single such preparation, even with $a_0=b_0=0$, for which $\norm{c(t)-\ind_E}_1/R(t)\to\infty$.
\end{example}
\Needspace{5\baselineskip}
\begin{proof}
Diffusion carries both mobile species through the core $G$, where a lasting supply of catalyst drives them toward equilibrium. No such transport fills a hole in the catalyst itself.
The formula $c=c_0 e^{\gamma t}/(1+c_0(e^{\gamma t}-1))$ preserves all holes and the core floor. Put $A=a-1$, $B=b-1$, $2V=\av{A^2+B^2}$. Then
\[
 -V'=d_A\norm{\nabla A}_2^2+d_B\norm{\nabla B}_2^2+
 k\av{c(A^2-AB+B^2)}.
\]
The quadratic dominates $(A^2+B^2)/2$. Apply \eqref{obs} to $A$ and $B$. Thus $V'\le-2\rho V$ with $\rho=\min\{d_{\min}/[(1+2/g)C_P],kc_*g/4\}$. For $p>\max(2,\dim\Omega/2)$ interpolation bounds deviations and sources in $L^p$ by $O(e^{-2\rho t/p})$. Duhamel on the last unit interval with heat bound $C(1+s^{-\dim\Omega/(2p)})$ gives exponential convergence of both mobile fields in $L^\infty(\Omega)$.

Appendix~\ref{scope} gives the direct $L^\infty$ argument used in Lean.

The mobile estimate depends only on the core. Outside it we can therefore choose progressively smaller seeds to keep some patch far from equilibrium at every sufficiently late time. Choose disjoint patches in $E\setminus G$ of summable positive volumes $w_j\downarrow0$. Take $0<T_j\uparrow\infty$ with $\sup_{t\ge T_j} R(t)\le w_{j+1}^2$. On patch $j$ set $c_0=e^{-\gamma T_j}/2$, elsewhere on $E$ set one. Throughout $[T_j,T_{j+1}]$, patch $j+1$ is at most half full, so the ratio is at least $1/(2w_{j+1})$. Dominated convergence gives the finite-norm limits. If $\operatorname*{ess\,inf}_{E} c_0=0$, the formula also gives $\|c(t)-\ind_E\|_{L^\infty(E)}=1$ at every finite time.
\end{proof}
\begin{figure}[ht]
\centering\includegraphics[width=.94\linewidth]{memory.pdf}
\caption{One preparation, two measures of recovery. Left, the catalyst grows within its initial support but never reaches the last quarter of the interval. Right, its relative $L^1$ error (solid) remains substantial long after the upper bound on the relative mobile $L^2$ error (dashed) has become small. Each step down in the solid curve corresponds to growth on a patch with a smaller initial seed (Appendix~\ref{checks}).}
\label{fig:memory}
\end{figure}

Figure~\ref{fig:memory} shows how long a catalyst deficit can persist after the mobile error has become small. With $a_0,b_0$ fixed, a measure-preserving rearrangement of $c_0$ preserves the initial totals and the entire catalyst error curve. The limiting catalyst fields can nevertheless differ in $L^1$ by the measure of the symmetric difference of their supports. With positive catalyst diffusion, a nonzero seed instead acquires a global floor by heat comparison, then tends uniformly to one by logistic comparison.

\section[Active species and compatibility]{Active supports, local conservation and activation}\label{active}
In a mass-action network, a \emph{complex} lists the molecules on one side of a reaction. For instance, $2A+B$ is represented by $(2,1)$ in coordinates $(A,B)$. A reaction $e:\alpha_e\to\beta_e$ changes the concentrations in direction $\nu_e=\beta_e-\alpha_e$ at a rate proportional to $u^{\alpha_e}=\prod_i u_i^{\alpha_{ei}}$. We consider $d$ species and finitely many reactions with fixed bounded measurable rate coefficients $k_e(x)\ge0$ and equations
\[
 u_{i,t}=d_i\Delta u_i+R_i(x,u),\qquad R=\sum_e k_e(x)u^{\alpha_e}\nu_e.
\]
Mobile species have $d_i>0$ and Neumann boundary conditions. Immobile species have $d_i=0$. We assume \emph{complex balance} at a spatially constant reference $r\in(0,\infty)^d$. At almost every site the incoming and outgoing fluxes agree at each complex $\gamma$,
\[
 \sum_{e:\,\beta_e=\gamma}J_e(x)=\sum_{e:\,\alpha_e=\gamma}J_e(x),
 \qquad J_e(x)=k_e(x)r^{\alpha_e}.
\]
Individual reactions need not have reverse reactions. The directed cycle in Section~1 is an example.

We index initial profiles, or \emph{preparations}, by $f\in\mathcal F$ and write $u_0^f$ for the data and $u^f$ for the solution. We consider families of preparations because a recovery time useful for one initial pattern may fail for another. The network, rate fields $k_e(x)$ and diffusivities stay fixed. A reaction can nevertheless be active on different regions in different preparations because an immobile reactant or catalyst may be absent from part of the domain. We assume global mild solutions $u^f$ in a common box $0\le u_i^f\le U$ unless we prove this bound. We suppress $f$ when discussing one solution. Except in Remark~\ref{bulk-surface}, all species occupy the same bulk domain, as in related work on indirect diffusion \cite{indirect} and localized reactions \cite{localized}.

For local well-posedness we write Duhamel's formula with the heat semigroup for mobile species and the identity for immobile ones. On bounded sets the polynomial reaction field is Lipschitz, so the resulting map is a contraction for short times. Adding $Lu_i$ to the source and using damped evolution preserves nonnegativity since $R_i\ge-Lu_i$ on the box. Clipping inputs at both faces gives invariance of inward rectangles by the same comparison. Bounded solutions continue globally. We use the standard Neumann heat kernel estimates on smooth connected domains \cite{heat}, in particular a positive minimum at any fixed positive time.

\subsection{Support and the selected state}
Call a species active at a site if it is present there at positive times. Start with the species present initially at each site. First spread every mobile species present on a set of positive volume to the whole domain. Then alternate two operations. At each site add the products of every positive-rate reaction whose reactants are all listed there. Spread each newly listed mobile species globally once it appears on a set of positive volume. The lists stabilize because there are finitely many local presence and edge patterns and finitely many mobile additions.

To justify the construction, divide any positive time interval into successive subintervals, one per step. The damped Duhamel formula propagates each local production, and positivity of the heat kernel supplies each mobile spreading step. Conversely, the Duhamel map preserves the face on which $u_i(x)=0$ for $i\notin\mathcal A_f(x)$, where $\mathcal A_f(x)$ is the final list. Thus the active list $\mathcal A_f(x)$ describes the support at each positive time modulo null sets.

Call a complex active if every species it contains belongs to $\mathcal A_f(x)$. By construction, every positive-rate edge from an active complex ends at an active complex. Sum the balance identities over these complexes. Internal fluxes cancel, so the total incoming flux from outside is zero as well. We delete inactive coordinates and retain the positive-rate edges with active sources.

\paragraph{What diffusion can redistribute.}
Consider $A+E\rightleftharpoons A+F$ with only $A$ mobile. Diffusion can change the amount of $A$ in a subregion while preserving its total over $\Omega$. In contrast, $g(x)=u_E(0,x)+u_F(0,x)$ is conserved separately at each site. At unit rates the difference $u_E-u_F$ has time derivative $-2u_A(u_E-u_F)$. A positive mean of $A$ gives an eventual positive lower bound by heat propagation. Both immobile concentrations therefore approach $g(x)/2$. This is spatial memory even when both immobile species are present everywhere. Their domain-wide totals cannot specify the function $g$.

This distinction determines which constraints to impose in a general network. The spreading step makes the active mobile list $M$ independent of the site. We treat each possible $M$ separately. A local type $P$ records the active species and the positive-rate reactions with active sources at a site. Its cell $P_f$ consists of the sites of that type for preparation $f$. Let $S_P$ be the span of the reaction increments in active coordinates. A weight in $S_P^\perp$ gives a linear combination of concentrations unchanged by these reactions. Since every cell shares the same mobile list, the projection $\pi_M$ onto mobile coordinates takes values in the same space $\R^M$ for every type. We need two kinds of weights, one for quantities conserved at each site and one for quantities conserved after integration. Define
\[
 K_P=S_P^\perp\cap\ker\pi_M,\qquad \mathcal{T}=\bigcap_{\mu(P_f)>0}\pi_M S_P^\perp.
\]
The first space, $K_P$, consists of weights involving only immobile species. Their weighted sums are conserved \emph{pointwise}. The second space, $\mathcal{T}$, lists the mobile weights that can be completed to a reaction invariant on every cell of positive volume. The mobile weights must agree across cells so that diffusive fluxes across cell boundaries cancel.

For each $b\in \mathcal{T}$ choose a linear completion, or lift, $L_P b\in S_P^\perp$ with $\pi_M L_P b=b$. Integration of the equations now gives a conserved \emph{global} quantity, called a charge,
\[
 Q_b(u)=\sum_P\int_{P_f}L_P b\cdot u\dd .
\]
For example, suppose $A,B$ diffuse and the catalyst $C$ in $A+C\rightleftharpoons B+C$ is immobile, with both pools active and $C$ present on a patch $E$ of volume strictly between zero and one. On $E$, in coordinates $(A,B,C)$, the space $K_E=\operatorname{span}\{(0,0,1)\}$ records $c(x)$ pointwise, while the mobile weights must be multiples of $(1,1)$. Off $E$ no reactions are active, so any mobile weights are allowed. The common space is therefore $\mathcal{T}=\operatorname{span}\{(1,1)\}$. Lifting $(1,1)$ to $(1,1,0)$ on $E$ gives $Q_{(1,1)}=\int(a+b)\dd$. If the patch disappears, $\mathcal{T}$ expands to $\R^2$ and the two totals become separately conserved. Section~\ref{emerging} asks what happens while the patch is still present but shrinking.

A lift can also assign nonzero weight to an immobile species. In $A+E\rightleftharpoons F$ with only $A$ mobile, the amount of $A$ alone changes. On the full active list the mobile weight $1$ lifts to $(1,0,1)$ in coordinates $(A,E,F)$, so $\int(u_A+u_F)\dd$ is conserved.

Two profiles are compatible if their pointwise $K_P$ projections agree and all their global charges agree. Different lifts can change the value of a charge by a local invariant integrated over the cells. They leave the charge \emph{difference} between profiles with identical local invariants unchanged.

We select the equilibrium by minimizing entropy subject to these constraints. Write the Boltzmann relative entropy density as $h_r(v)=\sum_i[v_i\log(v_i/r_i)-v_i+r_i]$ on active coordinates with $0\log 0=0$. All state integrals below use this restriction.
\begin{lem}[Selection]\label{selection}
There is a unique compatible positive active state $q$ with constant mobiles and $\log(q/r)\in S_P^\perp$ locally. Extended by zero on inactive coordinates, it is stationary and minimizes $\int h_r$ among compatible nonnegative integrable profiles of finite entropy. For compatible bounded profiles,
\begin{equation}\label{identity}
 H_q(v):=\int h_q(v)\dd=\int [h_r(v)-h_r(q)]\dd .
\end{equation}
\end{lem}
\begin{proof}
We enforce the two kinds of constraints in separate steps. First fix the local inventories and optimize independently at each site. Then choose a single vector of multipliers $b$ so that the resulting profile also has the correct global charges.

Take $m=u(1)$ as a bounded compatible witness. The support construction above gives $m_i(x)>0$ almost everywhere on the active set of species $i$. For $b\in \mathcal{T}$ and $x\in P_f$, choose the log ratios $w_b(x)$ to minimize
\[
 \Phi_x(w)=\sum_i(r_i e^{w_i}-m_i(x) w_i)
 \quad\text{over }w\in L_P b+K_P,\qquad q_b=r e^{w_b}
\]
with componentwise operations. Positivity of $m_i(x)$ makes each summand coercive, and strict convexity gives uniqueness. Differentiation along $K_P$ gives $q_b-m\in K_P^\perp$, exactly the required local laws. The mobile log ratios are $b$, independent of $x$.

For fixed $b$ the minimizer is measurable. In the variables $(m,w)$ its defining conditions are closed relative to $m>0$, by comparison with every fixed competitor. Restricting $w$ to a compact set and projecting therefore gives a relatively closed set of $m$'s. This proves measurability by compact exhaustion. We also have, with $C$ depending only on $r$ and the common box,
\[
 \tfrac12 r_i e^{w_i}+m_i(x)|w_i|\le \Phi_x(w)+C .
\]
Indeed the exponential dominates every linear term of bounded slope on the positive half-line, and on the negative half-line $-m_i w_i=m_i|w_i|$. Comparing with $L_P b$ now bounds $q_b$ uniformly in $x$ for fixed $b$, even when $m_i$ has no positive lower bound.

Set $\Psi(b)=\int\Phi_x(w_b)\dd$. The same estimate controls $|b_i|\int m_i\dd$ by $\Psi(b)+C$ on each mobile coordinate, so sublevel sets are bounded. The tangent inequality at $w_b$ gives
\[
 \Psi(c)\ge \Psi(b)+Q_{c-b}(q_b-m)
\]
because the local part of $w_c-w_b$ pairs to zero with $q_b-m$. Hence $\Psi$ is lower semicontinuous and has a minimizer $b$ on $\mathcal{T}$. To check the charges, fix $d\in \mathcal{T}$ and use $w_b+tL_Pd$ as a competitor at $b+td$. Its integrated cost has a minimum at zero. The boundedness of $q_b$ and the finite list of lifts justify differentiation and give $Q_d(q_b-m)=0$.

Thus $q=q_b$ is compatible and its log ratios lie in $S_P^\perp$. Normalized monomials agree across each retained edge, so vertex balance gives stationarity. For any candidate with the stated properties, the common mobile log ratios give a vector $b\in \mathcal{T}$. In the pointwise entropy identity
\[
 h_r(v)-h_r(q)=h_q(v)+\log(q/r)\cdot(v-q)
\]
the part $\log(q/r)-L_P b\in K_P$ cancels before integration, even for unbounded logarithms. The lift pairing integrates to zero. For the constructed $q$ this gives \eqref{identity} and minimality for every integrable competitor of finite entropy. For two candidates, adding the two pointwise identities with roles reversed leaves the sum of their mutual relative entropies equal to an integrable lift pairing of integral zero. Nonnegativity and strictness give uniqueness.
\end{proof}

\paragraph{Entropy dissipation.} Two mechanisms dissipate the relative entropy $H_q(u)$. Diffusion smooths the mobile fields, and reaction drives the two ends of each active edge toward equal normalized monomials. Put $s=u/r$ componentwise and define
\[
 D=4\sum_{i\in M}d_i\int|\nabla\sqrt{u_i}|^2\dd+
 \int\sum_e J_e(\sqrt{s^{\alpha_e}}-\sqrt{s^{\beta_e}})^2\dd .
\]
For $t\ge a\ge0$,
\begin{equation}\label{budget}
 H_q(u(t))+\int_a^t D(\tau)\,d\tau\le H_q(u(a)).
\end{equation}
To prove \eqref{budget}, test with $\log(s_i+\epsilon)$, $0<\epsilon\le1$, using the scalar chain rule for immobile species and the energy chain rule for forced heat equations. The latter follows by time smoothing in $L^2(H^1)$ with derivative in $L^2(H^{-1})$ at fixed $\epsilon$, where the test has bounded derivative on the box. The drop of the integrated entropy $h_r(u+\epsilon r)$ equals the space-time integral of
\[
 \sum_{i\in M}\frac{d_i|\nabla u_i|^2}{u_i+\epsilon r_i}
 +\sum_e J_e s^{\alpha_e}
 \log\frac{(s+\epsilon)^{\alpha_e}}{(s+\epsilon)^{\beta_e}} .
\]
Each reaction term is bounded below by $-J_e(s+\epsilon)^{\beta_e}$. Indeed, when the logarithm is negative we can decrease the term by replacing $s^{\alpha_e}$ by $(s+\epsilon)^{\alpha_e}$ and then apply $\log z\le z-1$ to the reciprocal ratio. This uniform lower bound permits Fatou's lemma on the time window. At positive times all active coordinates are positive almost everywhere. Complex balance gives $\sum_e J_e(s^{\beta_e}-s^{\alpha_e})=0$ by grouping terms at each complex. We may therefore write the limiting reaction sum as
\[
 \sum_e J_e\left[s^{\alpha_e}\log\frac{s^{\alpha_e}}{s^{\beta_e}}
                  -s^{\alpha_e}+s^{\beta_e}\right].
\]
Applying $x\log(x/y)-x+y\ge(\sqrt x-\sqrt y)^2$ to each edge gives the reaction part of $D$ as a lower bound.

The limiting diffusion integral is finite and equals the root gradient term by the Sobolev chain rule applied first to $\sqrt{u_i+\epsilon r_i}$ and then by dominated convergence of the gradients. The endpoint entropies converge by bounded convergence, including at time zero. Equation~\eqref{identity} gives \eqref{budget}. The common box $[0,U]^d$ gives a single constant $B$ bounding $\int h_r(u_0)\dd$, hence also $\int h_r(q)\dd$ and $H_q(u_0)$, throughout the family.

\begin{center}
\small
\begin{tabular}{@{}p{.205\linewidth}p{.74\linewidth}@{}}
\toprule
\multicolumn{2}{@{}l}{\textbf{Notation for a preparation $f$}}\\
\midrule
$\mathcal A_f(x),\ M$ & Active species at $x$ and the active mobile species common to all sites.\\
$P,\ P_f$ & Local type (active species and reactions) and the region of that type.\\
$S_P$ & Span of the reaction increments on type $P$.\\
$K_P$ & Weights on immobile species giving a conserved sum at each site of type $P$.\\
$\mathcal T$ & Mobile weights that can be completed to invariants on every type of positive volume.\\
$L_P b,\ Q_b(u)$ & Lift (completion) of $b$ on type $P$ and the resulting global charge.\\
$H_q(u),\ D$ & Entropy relative to the target and dissipation in \eqref{budget}.\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Activation on finite windows}
A \emph{local siphon} is a nonempty subset of active species such that every reaction producing a member requires at least one member as a reactant. If the subset is absent, the local reactions alone cannot restore it. Diffusion can supply a missing mobile member.

For $J\subseteq M$ measure the least initial supply in a local siphon with mobile part $J$,
\[
 \sigma_J(x)=\min\left\{1,\ \min_{\substack{Z\subseteq\mathcal A_f(x)\ \text{local siphon}\\ Z\cap M=J}}\ \sum_{i\in Z}u_{i,0}^f(x)\right\}.
\]
Set $\sigma_J(x)=1$ when there is no such siphon. Group preparations in $\mathcal F$ by their active mobile list $M$. On each nonempty subfamily we require
\begin{align}
 &\inf_f\av{\sigma_J}>0\qquad(\varnothing\ne J\subseteq M),\tag{SM}\\
 &\lim_{\delta\downarrow0}\sup_f\mu\{\sigma_\varnothing\le\delta\}=0.\tag{SI}
\end{align}
Diffusion explains the different tests. A mobile member can bring supply from elsewhere, so \cond{SM} asks for a lower bound on an average. A purely immobile siphon has to draw on its own local supply, so \cond{SI} limits the volume of sites where that supply is small.

In \cond{SM} the minimum is taken \emph{before} averaging. The least supplied siphon may differ from site to site, and two immobile reactants cannot diffuse toward each other. Example~\ref{seg} shows how separate averages can miss the resulting delay.

For a time interval $I$, consider the fraction of the domain where at least one active species is scarce:
\[
 \lim_{b\downarrow0}\ \sup_f\sup_{t\in I}
 \mu\{x:\min_{i\in\mathcal A_f(x)}u_i^f(t,x)<b\}=0 .
\]
An empty minimum is infinite. \emph{Finite-window activation} \cond{Act} requires this limit for every $I=[\tau,T]$ with $0<\tau<T<\infty$. \emph{Late lower-tail control} \cond{Tail} requires it for some $I=[t_0,\infty)$ with $t_0>0$. In the first test the concentration threshold may depend on $T$. In the second it must work however long we wait.

\begin{lem}\label{activation}
The two seeding conditions \cond{SM} and \cond{SI} together are equivalent to finite-window activation \cond{Act}, even when the partition into active types varies across preparations.
\end{lem}
\begin{proof}
\emph{Which sites can we afford to discard?} Fix a tolerated volume $\epsilon>0$ and a window $[\tau,T]$. Let $0<m\le1$ be a common margin in \cond{SM}, taking $m=1$ if there are no mobile species. For each nonempty $J\subseteq M$, the set $\{\sigma_J>m/2\}$ has volume at least $m/2$ since $\sigma_J\le1$. We will discard less than $\min(\epsilon,m/2)$ in total, preserving a witness for every such $J$.

First discard sites with some $0<k_e<\rho$ or with $\sigma_\varnothing\le d$. Fixed rate fields and \cond{SI} let us choose $\rho,d>0$ so this costs less than half our allowance. Decrease $d$ further to ensure $d\le m/2$. Mark each initially supplied species with concentration at least $d/(1+\#\text{species})$. Whenever $\sigma_J>d$, every siphon with mobile part $J$ contains a marked species. Group the remaining sites by active list, enabled edges and marks. There are at most $B_0$ such groups, with $B_0$ depending only on the network. Discard groups of volume below $\eta>0$, choosing $B_0\eta$ smaller than the remaining allowance.

\emph{From marks to concentrations.} Run the support construction on the retained groups starting from the marks. If a nonempty set $J$ of mobile species is still missing at termination, the missing species in each group form a siphon with mobile part $J$. This contradicts the surviving witness for $J$. If only immobile species are missing in a group, that group contains an unmarked purely immobile siphon, also impossible.

The construction takes at most $B_0$ times the number of species in rounds. Allocate a fixed positive delay before $\tau$ to each round. A seed or an earlier floor persists locally with loss factor at least $e^{-LT}$. For a reaction step, multiply the input floors with their stoichiometric powers and the rate floor $\rho$, then integrate the resulting source bound over part of the delay. For mobile outputs the heat kernel spreads this supply from a group of volume at least $\eta$ during the remaining delay. The finite iteration gives a common floor through $T$ outside the discarded sites.

\emph{Why both tests are necessary.} If \cond{SM} fails, choose a sequence with $\av{\sigma_J}\to0$ for some nonempty $J$. Select a minimizing siphon at each site with $\sigma_J<1$ and select $J$ elsewhere. Ties are resolved measurably using a fixed ordering of the finitely many subsets. Let $X(t)$ be the integrated sum of the selected concentrations. The mobile weights are constant, so diffusion cancels. On a siphon every production monomial contains a selected factor. The common box bounds the other factors, and the exceptional volume is at most $\av{\sigma_J}$. Thus $X(0)\le C\av{\sigma_J}$ and $X'\le C(X+\av{\sigma_J})$. Gronwall gives $X(1)\to0$, contradicting \cond{Act}. If \cond{SI} fails, select minimizing purely immobile siphons on $\{\sigma_\varnothing\le d\}$ and nothing elsewhere. Along a sequence $d\downarrow0$ these sets retain positive volume, yet $X(0)\le d$ and $X'\le CX$, giving the same contradiction.

\end{proof}

\begin{example}[Spatial segregation and encounter delay]\label{seg}
For unit reversible pairs $B+C\rightleftharpoons A+B+C$, $A\rightleftharpoons A+B$, $A\rightleftharpoons A+C$, let only $A$ diffuse. Start at $a_0=0$ and take $(b_0,c_0)=(1-\xi,\xi)$ on one half of the domain and $(\xi,1-\xi)$ on the other, with $0\le\xi\le1/2$. The two mixed minimal siphons $\{A,B\}$ and $\{A,C\}$ have means $1/2$, yet on each half one of $a_0+b_0$ and $a_0+c_0$ equals $\xi$ and the other equals $1-\xi$. Thus $\sigma_{\{A\}}=\xi$ everywhere for $\xi>0$. At $\xi=0$ the reactants $B,C$ never meet. The actual active list is smaller and the profile is stationary. For positive $\xi$, $bc\ge\xi(1-\xi)$ and comparison drives $a$, then both immobile species, to one. Yet the concentration $z$ of the initially scarcer immobile species at each site obeys $z'=a(1-z)$. The other immobile concentration is at most one, so $bc(1-a)\le z$. Since $z^\prime\le a$, heat comparison and Gronwall give $\norm a_\infty+\norm z_\infty\le\xi e^t$. Separate averages miss the encounter delay.
\end{example}
\section[Emerging conservation laws]{Uniform attraction and emerging conservation laws}\label{emerging}
Each preparation may converge to its own equilibrium. We ask whether a single waiting time suffices to bring \emph{every} preparation within a given tolerance of its target and keep it there. More precisely, for either the integrated Euclidean distance or the relative entropy $H_{q^f}$, the supremum of the error over $f$ and $t\ge T$ must tend to zero as $T\to\infty$. Throughout this section integrals use normalized volume. Table~\ref{tests} distinguishes the conditions on the initial data from those on the subsequent evolution.

\begin{table}[!htb]
\centering
\caption{Conditions for uniform attraction. Theorem~\ref{charges} defines \cond{Emerg} and Section~\ref{boundary} defines \cond{Pers}.}\label{tests}
\medskip
\small\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{.58\linewidth}@{}}
\toprule
Test & Meaning & What must hold uniformly?\\
\midrule
\cond{SM}& Mobile seeding & For each nonempty mobile subset $J$, the mean of $\sigma_J$ stays bounded away from zero.\\
\cond{SI}& Immobile seeding & Sites with an almost empty purely immobile siphon occupy vanishing volume.\\
\cond{Act}& Activation & On each finite positive time window, lowering the threshold makes the volume with a scarce active species arbitrarily small.\\
\cond{Tail}& Late control & After a common start time, each volume tolerance has one threshold valid forever.\\
\cond{Emerg}& Emerging laws & Initial charge discrepancies vanish as the regions that can change those charges disappear.\\
\cond{Pers}& Mobile persistence & Each active mobile mean stays above a positive constant after a common time.\\
\bottomrule
\end{tabular}
\[
\begin{array}{rcll}
\cond{SM}\ \text{and}\ \cond{SI}&\Longleftrightarrow&\cond{Act}&\text{Lemma~\ref{activation}}\\
\cond{Act}&\nRightarrow&\cond{Pers}&\text{Theorems~\ref{counter} and~\ref{six}}\\
\text{Under (Act)}\quad\cond{Pers}&\Longleftrightarrow&\cond{Tail}&\text{Theorem~\ref{reduce}}\\
\text{Under (Tail)}\quad\cond{Emerg}&\Longleftrightarrow&\text{uniform attraction}&\text{Theorem~\ref{charges}}
\end{array}
\]
\parbox{\linewidth}{Theorems~\ref{orders} and~\ref{cuts} give $\cond{Act}\Rightarrow\cond{Tail}$ under their mobility and reaction hypotheses. In a fixed positive class, Theorem~\ref{siphon} gives uniform attraction when every boundary pattern has a conservation certificate.}
\end{table}
\Needspace{12\baselineskip}
\subsection*{A shrinking patch and two initial profiles}

On the reflecting unit interval let the immobile catalyst $C$ have concentration $c=\ind_{[0,h]}$, with $0<h\le1/2$. Take unit rates and mobile diffusivities for $A+C\rightleftharpoons B+C$. To isolate the effect of exchange, fix the total $a+b=2$ pointwise and write $a=1+z$, $b=1-z$. The half-difference $z$ solves
\[
 z_t=z_{xx}-2\ind_{[0,h]}z,\qquad z_x(t,0)=z_x(t,1)=0.
\]
Assume $|z_0|\le1/2$. Both pools stay above $1/2$ and the catalyst equals one wherever it is active. Thus scarcity plays no role here. For each $h$ the error decays exponentially by \eqref{obs}. The question is whether the waiting time can be chosen independently of $h$.

Integrating the equation shows that only the patch changes the mean. Since $|z|\le1/2$, we have $|\bar z(t)-\bar z_0|\le ht$. Heat contraction and Duhamel's formula also give
\[
\|z(t)\|_2\le|\bar z_0|+e^{-\pi^2t}\|z_0-\bar z_0\|_2+t\sqrt h.
\]
It follows that \emph{uniform decay holds exactly when $\bar z_0\to0$ along every sequence $h\to0$}. Necessity follows from the mean bound at any fixed time. For sufficiency choose a finite time first to make the heat term small, then take $h$ small enough to control the other two terms. The norm cannot increase thereafter. Widths bounded away from zero share a common bound by \eqref{obs}.

Compare two initial profiles of the same peak magnitude. For $z_0\equiv1/2$ the entire domain starts with an excess of $A$. Only reactions on the patch can remove it, so no common waiting time works as $h\to0$. For $z_0(x)=\cos(\pi x)/2$ the excess on one half offsets the deficit on the other. Diffusion alone can erase this imbalance. The second family therefore converges uniformly in $L^2$ even as the spectral gap vanishes.

When the patch disappears, the total amounts of $A$ and $B$ become separately conserved. Their difference is the new charge in this example. In a general network, removing a region can likewise remove the only reactions capable of changing a particular weighted sum. The next theorem asks whether the initial data and the target already agree, up to a vanishing error, on every such sum. The weights on mobile species must still be the same throughout the domain.

To see how to choose the retained types, follow a sequence along which each cell volume has a limit. Let $\mathcal C$ list the types with positive limiting volume. The other cells have total volume $\eta_f$ tending to zero. The test considers every possible choice of $\mathcal C$.

\begin{thm}[Emerging conservation laws]\label{charges}
Fix the domain, network, rates, reference, diffusivities and trajectory box. Allow the active regions, compatible classes and targets to vary with the initial preparation. Under late lower-tail control \cond{Tail}, uniform attraction in either $L^1$ or relative entropy $H_{q^f}$ is equivalent to the following compatibility test \cond{Emerg}.

For each mobile list and each nonempty collection $\mathcal C$ of possible types put
\[
\eta_f=\sum_{P\notin\mathcal C}\mu(P_f),\qquad
\mathcal{T}_{\mathcal C}=\bigcap_{P\in\mathcal C}\pi_M S_P^\perp.
\]
For $b\in \mathcal{T}_{\mathcal C}$ use fixed linear lifts on retained types and assign mobile weights $b$ and zero immobile weights to omitted types $P\notin\mathcal C$, giving a field $\ell_b$. Require along every sequence with $\eta_f\to0$ that
\[
\Delta_f=\sup_{|b|\le1,\ b\in \mathcal{T}_{\mathcal C}}
\left|\int\ell_b\cdot(u_0^f-q^f)\right|\longrightarrow0.
\]
The supremum is zero for the zero space. The discrepancy is independent of the lifts because $u_0^f$ and $q^f$ have the same local invariants.
\end{thm}
The target $q^f$ is selected using the full network, including reactions on the shrinking cells $P_f$ of omitted types $P$. The initial state and $q^f$ therefore agree on all original charges but can disagree on the new ones. The test asks whether this discrepancy $\Delta_f$ vanishes with the omitted volume.

When every retained type has positive volume, $\mathcal{T}\subseteq \mathcal{T}_{\mathcal C}$. For $b\in \mathcal{T}$ a full lift gives exact conservation. For $b\in \mathcal{T}_{\mathcal C}\setminus \mathcal{T}$, only reactions on the omitted region can change the corresponding charge, and that region has volume $\eta_f\to0$.

\begin{proof} Write $\widetilde Q_b(t)=\int\ell_b\cdot(u(t)-q)$ for the discrepancy in the emergent charge. The mobile weights $b$ are constant in space, so the heat terms integrate to zero. On each retained cell $\ell_b\in S_P^\perp$, so the reaction terms there vanish as well. In particular,
\[
|\widetilde Q_b(t)-\widetilde Q_b(0)|\le C|b|t\eta_f .
\]
All lift norms are bounded over the finite lists. Choose a fixed time of small uniform error, then let omitted volume vanish. This proves necessity from $L^1$ alone.

\emph{Why look at an earlier time?} Dissipation must become small somewhere in a long interval. But waiting too long may allow the small omitted region to change the charge appreciably. We therefore look for a time long enough for the first effect and short enough to prevent the second. Entropy monotonicity will carry the estimate forward.

Suppose \cond{Emerg} holds but $H_{q_n}(u_n(t_n))\ge e>0$ for $t_n\to\infty$. Pass to a subsequence with one mobile list and convergent type masses. Retain exactly the types of positive limiting mass. Write $\eta_n$ for the omitted volume. On $[L_n/2,L_n]$, where $L_n=\min(\sqrt{t_n},1/\sqrt{\eta_n})$ with the second entry infinite at zero, choose a time of finite dissipation $D_n\le 3(B+1)/L_n$ by the entropy budget in Section~\ref{active}. Call the profile there $v_n$. Its entropy is still at least $e$. For each fixed lift the charge discrepancy tends to zero since $\Delta_n+L_n\eta_n\to0$. At $t_n$ itself we have no such guarantee.

\emph{What would exactly zero dissipation tell us?}
Pass to a further subsequence so the mobile means converge to $m$. On each type $P$ let $d_P(v)$ be the distance of $v_M$ to $m$ plus the sum of the reaction terms in $D$ at $v$, with each enabled rate replaced by one. This continuous function vanishes at a positive state precisely when
\[
 v_M=m,\qquad \log(v/r)\in S_P^\perp.
\]
Indeed the two normalized monomials agree on every enabled edge, so taking logs gives orthogonality to its increment.

On the union of the retained cells $d_P(v_n)$ tends to zero in measure. For the mobile part this follows from Poincaré and $|\nabla v_i|^2\le4U|\nabla\sqrt{v_i}|^2$. For reactions, discard sites where some fixed rate is positive but below $\lambda$. Their volume tends to zero with $\lambda$, and the integral of the remaining reaction terms is at most $D_n/\lambda$.

Every retained cell has volume bounded below. By \cond{Tail} we may restrict to a compact positive box while keeping at least half of each such cell. Choose a point in each restricted cell with $d_P(v_n)\to0$ and take limits. This gives a positive zero on each type, hence a common mobile weight $b=\log(m/r_M)\in \mathcal{T}_{\mathcal C}$. If the mobile list is empty, use $b=0$. Fix the lift field $\ell_b$, writing $L_P b$ for its value on each retained cell. At \emph{every} positive zero on type $P$, $\log(v/r)-L_P b\in K_P$.

\emph{Why can the targets vary without a common upper bound?}
For an arbitrary vector $w$ define
\[
 F_w(v)=h_r(v)-w\cdot v+\sum_i r_i(e^{w_i}-1).
\]
This function is nonnegative and vanishes at $v=r e^w$. Whenever $w-\ell_b\in K_P$, local compatibility gives
\[
 h_r(v_n)-h_r(q_n)-\ell_b\cdot(v_n-q_n)
 =F_w(v_n)-F_w(q_n)\le F_w(v_n).
\]
With $w=\ell_b$ this bounds the left side uniformly on the entire trajectory box, including omitted cells. On a retained type, at each positive zero $v$ of $d_P$ take $w=\log(v/r)$. Then $F_w$ is arbitrarily small in a neighborhood of $v$. On any compact positive box, these neighborhoods cover the zero set and $d_P$ has a positive minimum on their complement if it is nonempty. Thus the positive part of the left side tends to zero in measure, by \cond{Tail} and $\eta_n\to0$. Its integral tends to zero by the uniform bound. Restoring the vanishing charge contradicts the entropy gap.

Finally $h_y(x)\ge(\sqrt x-\sqrt y)^2$. Entropy minimization bounds the target masses uniformly by superlinear growth of $h_r$. Cauchy--Schwarz now gives uniform $L^1$ attraction.
\end{proof}

\paragraph{Uniformly tight target tails and necessity of seeding.} For a fixed partition \cond{Emerg} holds automatically. We say the targets have \emph{uniformly tight active lower tails} if
\[
 \lim_{\delta\downarrow0}\sup_f\mu\{x:\min_{i\in\mathcal A_f(x)}q_i^f(x)<\delta\}=0 .
\]
Under this assumption, uniform $L^1$ attraction forces both seeding conditions by the necessity argument in Lemma~\ref{activation}. Indeed, first choose $b>0$ so that few sites have any active target below $2b$. Then choose a common late time after which the integrated error divided by $b$ is small. Outside these two exceptional sets every active concentration is at least $b$. Activation handles the intervening finite window, so \cond{Tail} follows as well.

Without target tightness, stationary positive constants tending to zero defeat necessity of \cond{SM}.
The fixed-rate hypothesis in Theorem~\ref{charges} also matters. Give both directions of $A\rightleftharpoons B$ rate $1/n$ and start from $(3/2,1/2)$. There is just one active type, and both concentrations remain at least $1/2$. Yet the imbalance $e^{-2t/n}$ decays arbitrarily slowly as $n$ increases.

\subsection{A lower bound for the settling time}
The charge estimate in Theorem~\ref{charges} also bounds the time needed to reach a prescribed $L^1$ accuracy. For a unit direction $b$, let $L_b=\|\ell_b\|_\infty$ and let
$J_b=\int_{\rm omitted}\sup_{v\in[0,U]^{\mathcal A_f(x)}}|b\cdot R_M(x,v)|\dd$.
If $\norm{u(t)-q}_1\le\epsilon$, the same integrated equation gives
\[
 |\widetilde Q_b(0)|\le L_b\epsilon+tJ_b,\qquad
 t\ge\frac{(|\widetilde Q_b(0)|-L_b\epsilon)_+}{J_b}\quad(J_b>0).
\]
If $J_b=0$ use the first inequality. Taking common bounds $L_*$ on lift norms and $J_*$ on mobile source magnitudes gives $\Delta_f\le L_*\epsilon+t\eta_f J_*$. A vanishing discrepancy supplies no positive delay bound.
\subsection{How much integrability does the charge test need?}\label{integrability}
\begin{cor}[An extension without a common ceiling]\label{vitali}
The equivalence in Theorem~\ref{charges} holds for global profiles with the same support and compatibility structure, \cond{Tail}, the integrated balances for lifts, \eqref{identity} and \eqref{budget}, if the reference entropy densities are uniformly integrable in space over preparations and times and the reaction magnitudes are uniformly integrable in space over preparations and times. For reactions it suffices to control their absolute values integrated over arbitrary unit time windows, uniformly on sets of small spatial volume. A uniform spatial $L^p$ bound with $p>\max(1,\max_e|\alpha_e|_1)$ suffices for these integrability hypotheses.
\end{cor}
\begin{proof}
Write $\omega(\eta)\to0$ for a common upper bound on reaction integrals over sets of volume $\eta$ during any unit window. The charge drift becomes $C|b|(1+t)\omega(\eta)$, which proves necessity. For sufficiency use $\omega(\eta_n)$ in place of $\eta_n$ in the earlier-time choice. Bounded entropy gives bounded masses. Poincar\'e for $\sqrt{v_i}$ and Cauchy--Schwarz give
\[
 \|v_i-(\av{\sqrt{v_i}})^2\|_1
 \le 2\|\sqrt{v_i}\|_2\sqrt{C_P}\|\nabla\sqrt{v_i}\|_2 .
\]
This proves mobile homogenization. The upper tails are small in measure by the mass bound, so the compact positive boxes in the proof still suffice. The positive part of the adjusted entropy difference is dominated by $F_{\ell_b}(v_n)$, uniformly integrable by hypothesis and boundedness of the fixed lifts. Vitali's theorem replaces the uniform bound. The remaining entropy and mass argument is unchanged. The power condition follows by H\"older and subpower growth of the logarithm.
\end{proof}
A bound on the integral of entropy alone need not make its density uniformly integrable. This argument neither constructs weak solutions nor infers the budget for them. In particular it does not supply the chain rules needed to pass from a renormalized formulation to the hypotheses above. For the distinct question of weak--strong uniqueness in an entropy-dissipating setting see Fischer \cite{fischer}.
\Needspace{12\baselineskip}
\section[Mobile persistence]{Mobile persistence, boundary faces, and extinction}\label{boundary}
Lemma~\ref{activation} controls each finite time window. Theorem~\ref{reduce} shows that extending this control to all late times requires tracking only the mean of each mobile species. Theorem~\ref{siphon} then tests which patterns of missing species conservation laws exclude. Theorems~\ref{counter} and~\ref{six} show how the only mobile species can disappear, first with a spatially varying rate and then with constant positive rates.
We say that \emph{mobile persistence} \cond{Pers} holds if there are $t_m,m>0$ common to all preparations such that
\begin{equation*}\tag{Pers}\label{mp}
 \bar u_i(t)\ge m\qquad(t\ge t_m,\ i\in M).
\end{equation*}
This condition is vacuous if there are no mobile species.

Once the mobile concentrations have a common positive lower bound, they act as bounded, positive rate factors in the local equations for the immobile species. The difficulty is uniformity across sites. A conserved local amount can vary continuously with position, so a different persistence bound for each stoichiometric class may give no common positive bound. The next lemma translates nearby starting states to one reference point and absorbs the translation into the rate coefficients.

\begin{lem}[Uniform restart across classes]\label{restart}
Consider a finite weakly reversible mass-action ODE $u'=R(t,u)$ in $\R_+^d$ with measurable rates $k_e(t)\in[k_{e,\min},k_{e,\max}]\subset(0,\infty)$. For every $T\ge0$, each trajectory on $[0,T]$ starting in $[\delta,U]^d$, $0<\delta\le U$, and remaining bounded above by $U$ has a positive coordinate floor independent of $T$, the rate history and the starting point in this box.
\end{lem}
\begin{proof}
We use the uniform endotactic permanence theorem \cite{permanence}, which builds on the affine approximation in \cite{affine}. Its precise input here is that for a \emph{single} positive initial point and a fixed compact positive rate box there is a common entry time into a compact positive set, uniform over all measurable histories, with global existence and uniqueness. For two species see also the invariant regions of \cite{cnp}. The endotactic condition requires a reaction pointing back toward higher levels whenever one points down. Precisely, for any linear functional $\ell$ on complexes and any edge $\alpha\to\beta$ with $\ell(\beta)<\ell(\alpha)$, some edge $\alpha^\prime\to\beta^\prime$ satisfies $\ell(\alpha^\prime)<\ell(\alpha)$ and $\ell(\beta^\prime)>\ell(\alpha^\prime)$. Weak reversibility gives this directly. For an edge pointing from a higher to a lower level, take a path in its component from a minimum vertex to the downward source. The first upward edge has strictly lower source level than the downward source.

\emph{From one initial point to a neighborhood.} For a trajectory starting at $z$ near $u_*$, translate the trajectory to start at $u_*$. Ratios of the original and translated monomials then modify the rates. We first allow enough room for these changes.

Enlarge the coefficient interval for edge $e$ by multiplying its endpoints by $2^{-\|\alpha_e\|_1}$ and $2^{\|\alpha_e\|_1}$, respectively. Fix $u_*\in[\delta,U]^d$. Let $T_{u_*},m_{u_*}$ be the entry time and eventual floor from $u_*$ for this enlarged box. Choose $L$ so that $R_i(y)\ge-Ly_i$ throughout $[0,U+1]^d$ for those coefficients. Write
\[
 a_{u_*}=\min(1,\delta e^{-LT_{u_*}},m_{u_*}).
\]
For an actual trajectory $u$ from $z$ with $\|z-u_*\|_\infty<a_{u_*}/4$, set $y=u+u_*-z$. Until a first hit of $\min_i y_i=a_{u_*}/2$, every $u_i/y_i$ lies in $[1/2,3/2]$. Thus $y$ solves the equations from $u_*$ with unchanged reaction vectors and coefficients
\[
 \widetilde k_e(t)=k_e(t)\prod_i(u_i(t)/y_i(t))^{\alpha_{ei}}
\]
in the enlarged box. Extend this history arbitrarily inside that box after the putative hit. Uniqueness identifies the trajectory up to the hit. Before $T_{u_*}$, bounded loss gives $y_i\ge\delta e^{-LT_{u_*}}$ since $y\le U+1$ there up to the hit. At later hits the floor $m_{u_*}$ applies. Thus the fixed-start bound $a_{u_*}$ holds on every positive finite trajectory segment from $u_*$ bounded by $U+1$ with the enlarged rate bounds, independently of the segment length. In particular either case contradicts a hit. Hence $u_i>a_{u_*}/4$ forever. A finite subcover of the compact restart box proves the assertion.
\end{proof}

\Needspace{10\baselineskip}
\begin{thm}[Reduction to mobile means]\label{reduce}
Assume finite-window activation \cond{Act}. Then late lower-tail control \cond{Tail} is equivalent to persistence of the mobile means \cond{Pers}. In a fixed class (same active partition, local invariants and global charges), either condition is equivalent to uniform attraction.

For families with uniformly tight active target tails we may also test activation from the initial data. Uniform attraction in $L^1$ or relative entropy is then equivalent to the two seeding tests \cond{SM} and \cond{SI}, compatibility with emerging laws \cond{Emerg}, and mobile persistence \cond{Pers} together. Without target tightness these four conditions still suffice.
\end{thm}
\begin{proof}
\cond{Tail} gives a mean floor by keeping half the volume for each globally active mobile. Conversely, one heat delay after \eqref{mp} gives a pointwise floor by
$u_i(t+1,x)\ge e^{-L}\min_{y,z\in\overline\Omega} p_{d_i}(1;y,z)\bar u_i(t)$ with $p$ the Neumann kernel. Fix this restart time. For any prescribed volume tolerance discard tiny positive rates using the fixed ambient fields, then tiny active immobile values at restart using \cond{Act}. For each preparation this single discarded set suffices for all future times.

\emph{Restarting the immobile equations.} At each remaining site the mobile concentrations now act as time-dependent rate factors bounded above and away from zero. To apply Lemma~\ref{restart}, project the complexes onto immobile coordinates. Every enabled edge lies on a directed cycle by balance, as seen by summing the balance over the reachable set of its destination. Projection sends cycles to closed walks. The resulting network is weakly reversible even if we retain loops and parallel edges. For a common indexing we may represent disabled edges by loops at the zero complex and pad unused coordinates by $1$. The rates $k_e(x)\prod_{i\in M}u_i(t,x)^{\alpha_{ei}}$ lie in a common compact positive interval. Fubini applied to the immobile integral equations on countably many finite windows supplies locally absolutely continuous representatives on a common full-measure set for this trajectory. The realized rates are admissible measurable histories even though coupled to the solution. Lemma~\ref{restart} supplies a common floor by taking a minimum over finitely many projected networks. Empty immobile lists need no estimate. This proves \cond{Tail}. Now use Lemma~\ref{activation}, Theorem~\ref{charges} and its target-tail converse. A fixed class has one positive active target, so its active lower tails are automatically tight.
\end{proof}

For illustration, take three immobile pools exchanging reversibly along a triangle. Let each pair be catalyzed in both directions by its own unchanged diffusing species. Heat profiles $1+a_j e^{-\pi^2t}\cos(\pi x)$ with $|a_j|\le1/2$ give a common rate box on the reflecting unit interval. Initial immobile values $(1+x,0.6,1.4)$ have a continuum of totals $3+x$. Applying a classwise theorem separately at each site would supply no common bound. The restart lemma uses one compact box.

\subsection{A finite-time entropy test and a necessary condition for failure}
\begin{cor}\label{test}
In a fixed class with \cond{Act} and at least one active mobile, uniform attraction is equivalent to existence of a finite $T\ge0$ such that
\[
 B_T=\sup_f H_q(u^f(T))<q_{\min}:=\min_{i\in M}q_i .
\]
\end{cor}
\begin{proof}
For $t\ge T$, Jensen's inequality and \eqref{budget} give
$(\sqrt{\bar u_i(t)}-\sqrt{q_i})^2\le h_{q_i}(\bar u_i(t))\le B_T$.
Thus $\bar u_i(t)\ge(\sqrt{q_i}-\sqrt{B_T})^2$ and Theorem~\ref{reduce} applies. The converse follows from uniform entropy convergence.
\end{proof}
\paragraph{A sharper threshold from the constraints.} Let $b_*$ be the infimum of $H_q$ over compatible profiles in the common box with at least one identically zero mobile coordinate, taking $+\infty$ for an empty set. Then $b_*\ge q_{\min}$ by Jensen, and $B_T<b_*$ suffices. Indeed if some mobile means tended to zero on this sublevel, weak compactness in $L^2$ would give a compatible boxed limit with a zero mobile. The local linear constraints are weakly closed, as are the global pairings. By \eqref{identity} the entropy is weakly lower semicontinuous, since the integral of $h_r$ is convex and norm continuous on the box. This contradicts the definition of $b_*$. Here the sublevel is $H_q\le B_T$ and hence has a strict gap from $b_*$. To apply either test rigorously, one needs an upper bound on entropy at time $T$ valid for the entire family. A numerical estimate without an error bound cannot certify entry below the threshold.

Convexity allowed us to use weak $L^2$ convergence in the entropy test. It does not let us pass nonlinear reaction identities to a weak limit. Immobile concentrations can oscillate in space without paying a diffusion cost, and averaging their concentrations can destroy an equality between monomials. We therefore keep the joint distribution of the local data and concentrations. This is the idea behind a Young measure.

Sample a site $x$ according to normalized volume $\mu$. Its \emph{mark} records the type, rates and local conserved quantities,
\[
 m(x)=\big(P(x),k(x),\pr_{K_{P(x)}}u_0(x)\big).
\]
A \emph{compatible limiting law} is a limiting joint distribution of marks and states in $[0,U]^d$ that preserves the class's mark distribution, pointwise constraints and global charges. In this description the mark stays fixed, but a given mark can be associated with a distribution of limiting concentrations.

\begin{cor}[A necessary boundary law]\label{law}
Under \cond{Act}, failure of uniform attraction in a fixed class requires a compatible limiting law of boxed states with constant mobiles, at least one missing mobile $i$, equal normalized monomials on all enabled edges and expected relative entropy at least $q_i$. Excluding all such laws suffices for uniform attraction.
\end{cor}
\begin{proof}
By Theorem~\ref{reduce} there are late endpoints $t_n\to\infty$ with one fixed mobile mean $m_n\to0$. Bounded loss gives $\bar u_i(t_n-s)\le e^{Ls}m_n$. Choose lengths
$\ell_n=\min(t_n/2,\log(1/m_n)/(2L))$ for $L>0$ increased if needed. These lengths diverge and the mean vanishes uniformly over the backward intervals. The entropy bound $B$ from Section~2.1 gives a time in each interval with $D\le 2(B+1)/\ell_n$. Jensen gives a limiting lower gap $h_{q_i}(0)=q_i$.

At each selected time record $(m(x),u(t,x))$ together so that each state remains paired with its own local constraints. Give the finite type set the discrete topology and take the closure of the bounded mark range. Its product with the state box is compact, so the joint laws have a weakly convergent subsequence. The prescribed mark marginal preserves cell masses and enabled positivity. The pointwise projection law passes by testing squared residuals, and global lift moments by linearity. Poincar\'e and the box force spatially constant limiting mobiles. On enabled types each continuous edge integrand $J_e(\sqrt{s^{\alpha_e}}-\sqrt{s^{\beta_e}})^2$ in $D$ must vanish almost surely. Finally \eqref{identity} and continuity of $h_r$ on the box preserve the gap.
\end{proof}
A feasible law need not be accessible. At unit rates for $A+B\rightleftharpoons2B$, let only $B$ diffuse. Then $(2,0)$ is edge-equal with the same global total as $(1,1)$ when both species are active. Theorem~\ref{orders} excludes approach in this example under \cond{SM} and \cond{SI}. First we ask which faces conservation alone can exclude.
\subsection{A finite test for accessible boundary faces}\label{faces}
Which losses can the stoichiometry and the choice of mobile species rule out, before solving any equations? The Petri net criterion of Angeli, De Leenheer and Sontag \cite{petri} and the geometry of siphons studied by Shiu and Sturmfels \cite{siph} suggest looking for a conserved quantity supported on the missing species. Spatially the missing immobile species can differ even between sites with identical reactions. One must allow several faces of the same type simultaneously.

A fixed positive class shares its active partition, local invariants of the immobile species, global charges and positive active target $q$. Fix the positive-volume types and mobile list. Within one type, $Y_1$ might be missing on one half and $Y_2$ on the other, with the same mobile species missing on both. We therefore allow several local siphons per type.

A pattern consists of a common $J\subseteq M$ and, for each type $P$, a nonempty collection of distinct local siphons $Z$ with $Z\cap M=J$. Allow also $Z=\varnothing$ when $J=\varnothing$, and require at least one nonempty $Z$ somewhere. A certificate consists of vectors
\[
 w_{PZ}\in S_P^\perp,\qquad w_{PZ}\ge0,\qquad
 w_{PZ,i}=0\ (i\notin Z),\qquad \pi_M w_{PZ}=b
\]
with the \emph{same} $b$ throughout, not all vectors zero. This is a finite linear feasibility test after normalizing the sum of all entries to one. Because the mobile weight is the same in every region, diffusive fluxes between regions cancel when we integrate the local sums. The resulting conserved quantity vanishes on the proposed pattern and is strictly positive at every positive profile. In the two-pair example on page~\pageref{two-pairs}, the local sum $Y_1+Y_2$ rules out losing both immobile forms at a site. In Theorem~\ref{six}, the siphon $\{B,C,E\}$ has no certificate (Section~\ref{open-questions}).

\begin{thm}[Spatial siphon alternative]\label{siphon}
A pattern admits no certificate if and only if some class containing a bounded strictly positive active profile also contains a stationary boundary profile realizing exactly this pattern on positive-volume pieces. The stationary profile may be taken equal to the reference on every surviving coordinate.

If all patterns with $J\ne\varnothing$ have certificates, every bounded family in a fixed positive class satisfies \cond{Pers}. If all patterns have certificates, such families converge uniformly in relative entropy and $L^1$ to the compatible target. Both conclusions use the entropy budget directly and require no ODE permanence theorem.
\end{thm}
\begin{proof}
A certificate gives a conserved integral even when the type is subdivided measurably. Indeed the common mobile weight extends to a global lift and the difference from that lift is pointwise conserved. Its integral is positive at a positive profile and zero on the proposed face.

Conversely divide each type into pieces of positive measure indexed by its listed $Z$, possible by nonatomicity. In the product of the active coordinate spaces with the piece-volume weighted inner product, let $V$ be the sum of the product of reaction spaces and all mobile redistributions with zero weighted sum for each mobile species. Its orthogonal complement consists precisely of reaction invariants with common mobile projection. Project $V$ onto the missing entries. If this subspace misses the strictly positive orthant, separation gives a nonzero nonnegative annihilator there. Extend the representing vector by zero in the weighted inner product. Redistribute the mobile species by $v/\alpha$ and $-v/\beta$ on pieces of volumes $\alpha$ and $\beta$. For mobile weights $b_1,b_2$, the volumes cancel in the weighted inner product, leaving $(b_1-b_2)\cdot v=0$ for every $v$. Thus $b_1=b_2$ without rescaling. Otherwise take $v\in V$ positive on all missing entries. Put $u=r$ off those entries and zero on them. Each enabled reaction has either both complexes meeting $Z$ or neither, since it lies on a directed cycle and the siphon condition propagates backwards. Hence the normalized monomials are equal and balance gives zero reaction. The mobile profile is constant. For small $\delta>0$, $u+\delta v$ is positive, bounded and compatible with $u$. This proves the exact alternative for faces. It makes no assertion that a positive trajectory reaches a feasible face.

For the dynamic statements, consider profiles of vanishing dissipation, sampled as in Theorem~\ref{charges}. Pass to a limiting joint law of type, local inventory, rates and state as in Corollary~\ref{law}. The construction of this law from small dissipation uses only compactness, Poincar\'e and the fixed mark marginal. The zero set of each state is a siphon or empty by edge equality. Its mobile part is common because the mobiles are constant. Keep exactly the pairs $(P,Z)$ of positive probability. If any coordinate vanishes with positive probability, these pairs form a pattern.

A certificate is impossible for that pattern, even if the conditional distribution of $Z$ given the mark is randomized. To see this, write $w_{PZ}=L_P b+k_{PZ}$ with $k_{PZ}\in K_P$. Compare the random state with the fixed target $q$ at the same mark. The target is a measurable function of type and local inventory by the local minimization in Lemma~\ref{selection} with fixed mobile multiplier. The $k_{PZ}$ pairing agrees pointwise, while the lift pairing agrees in expectation by the global charges. But the expected certified amount is zero at the random state and positive at $q$, a contradiction.

If a mobile mean tends to zero at late endpoints, the bounded-loss backward windows used in Corollary~\ref{law} give such a law with $J\ne\varnothing$ directly, without invoking Theorem~\ref{reduce}. This proves persistence. With certificates for all patterns the limiting states are positive almost surely. Their mobile values fix a common log multiplier, and local entropy minimization forces the unique state at each inventory with this multiplier. The expected charges then identify it with $q$ by Lemma~\ref{selection}. Thus the expected reference entropy converges to that of $q$ by bounded continuity. If a uniform entropy gap survived at late times, sampling small dissipation in the preceding half-interval and using \eqref{identity} and \eqref{budget} would contradict this convergence. The $L^1$ conclusion follows as before.
\end{proof}

\Needspace{10\baselineskip}
\paragraph{A class with global existence.}\label{two-pairs}
Suppose the mobile species share a diffusivity and a positive conserved weight supported on them alone. On each type suppose there is also a positive conserved weight supported on the immobile species alone. Empty groups require no weight. The mobile total solves the heat equation and the totals for immobile species are fixed pointwise. Taking the finite maximum of weight ratios gives a common box from bounded initial data and thus global existence by continuation. With the all-pattern test this gives unconditional attraction for fixed positive classes. For instance, take mobile forms $B_1,B_2$ and immobile forms $Y_1,Y_2$ with
\[
 B_1+Y_1\rightleftharpoons B_2+Y_2,\qquad
 B_1+Y_2\rightleftharpoons B_2+Y_1 .
\]
Both pairs can change both groups at once. Every siphon contains a whole group, since a surviving member of each group generates the two remaining forms. If both mobile species are missing, use their total throughout. Otherwise the missing immobile pair supplies a local certificate. The pointwise sum $Y_1+Y_2$ persists while its split equilibrates with the mobile pool.
\subsection{Activation without persistence}\label{loss}
This three-species example isolates the depletion mechanism and admits an end-to-end Lean construction of the solution. Theorem~\ref{six} will remove the need for a spatial rate and vanishing seeds. A catalyst can disappear at every fixed interior site and still consume enough mobile material to drive its mean to zero. The key is that the catalyst survives longest near one end of the vessel. As time passes, the region where it remains effective shrinks toward that end. The product left behind cannot diffuse back to this region.

\begin{thm}[Loss of the only mobile species]\label{counter}
On the reflecting unit interval, let $B$ diffuse with coefficient one and let $Y,C$ be immobile. For $0<A\le 10^{-30}$ take the reversible pairs
\[
 C+B\rightleftharpoons C+2Y,\qquad C\rightleftharpoons 4B
\]
with rates $1000$ and $A^2x^4$, respectively, equal in both directions of each pair. Start from $(B,Y,C)=(A/2,0,A^2x^3)$. The solution stays in the unit cube, has a positive compatible equilibrium and satisfies \cond{Act}. Yet
\[
  0<B(t,x)\le 2A(1+A^2t)^{-3/4}.
\]
Thus \cond{Pers} fails even for a single preparation in a fixed class.
\end{thm}

\begin{proof}
Write $F=1000C(B-Y^2)$ and $G=A^2x^4(C-B^4)$. The equations are
\[
 B_t=B_{xx}-F+4G,\qquad Y_t=2F,\qquad C_t=-G.
\]
The unit reference balances each pair. The reaction vectors have common orthogonal complement spanned by $(1,1/2,4)$ almost everywhere. There is no independent local immobile law. The conserved mean $M_0=\av{B+Y/2+4C}$ is positive. The equilibrium $(r^2,r,r^8)$ belongs to this class for the unique $r>0$ with $r^2+r/2+4r^8=M_0$.

The reaction field points inward or is tangent on every face of the unit cube. The clipped Duhamel construction of Section~\ref{active} therefore gives a global solution. Bounded loss rates keep $B$ positive and keep $C$ positive at each $x>0$. Production then makes $Y$ positive there at all positive times. On every compact positive time window the three concentrations have a common positive minimum on $[\delta,1]$ for each $0<\delta<1$, by joint continuity. The omitted interval has length $\delta$, proving \cond{Act}.

\paragraph{Why the powers three and four?}
As a first estimate, omit the reverse term $B^4$ in the equation for $C$. The resulting profile $\widetilde C=A^2x^3\exp(-A^2tx^4)$ satisfies
\[
 \int_0^1\widetilde C(t,x)\,dx=\frac{1-\exp(-A^2t)}{4t}\sim\frac1{4t}.
\]
The substitution $w=x^4$ works because the seed contains $x^3$. Thus $\widetilde C$ vanishes at every site, yet its spatial mean has a divergent time integral. This calculation suggests how diffusion could expose the whole mobile pool to a lasting loss. To prove the bound we must account for regeneration of $C$ and for the return of $B$ from $Y$.

\paragraph{How much can the immobile species return?}
Put $s=(1+A^2t)^{1/4}$, $u=sx$ and $z=C/A^2$. The scale $x\sim 1/s$ is where the cumulative loss rate $A^2tx^4$ is of order one. On any initial interval where $B\le 2A/s^3$, we claim
\[
 u^4\le 2\ \Longrightarrow\ z\ge x^3/9,\qquad
 1000zY^2+4A^2x^4z\le A/(10s^7).
\]
Indeed $z_s=4s^3x^4(B^4/A^2-z)$, so $z\ge x^3\exp(-(s^4-1)x^4)$. For the upper bound set $D=1+u^4/4$. A supersolution is
\[
 Z=2x^3/D^2-10A^2x^4/s^8.
\]
It starts above $x^3$ since $D(1,x)\le5/4$. The subtraction supplies a positive derivative to offset regeneration by $B^4$. Explicitly,
\[
 Z_s+4s^3x^4Z
 =\frac{4s^3x^7(2D-1)}{D^3}
 +\frac{80A^2x^4}{s^9}-\frac{40A^2x^8}{s^5}
 \ge \frac{64A^2x^4}{s^9}\ge 4s^3x^4 B^4/A^2 ,
\]
where $D\le 2s^4$ makes the first term dominate the last loss. Hence $z\le2x^3/D^2$. Now $Y_s=8000s^3z(B-Y^2)\le32000Ax^3/D^2$. Since $1+u\le4D$, integration gives $Y\le512000Ax^2u/(1+u)$. Finally $u^7\le1+u^8\le16D^2$ yields $zx^4\le32/s^7$. Since $C=A^2z$, the return flux $1000CY^2+4A^2x^4C$ divided by $A^2$ equals $1000zY^2+4A^2x^4z\le32(1000\cdot512000^2+4)A^2/s^7$, as claimed.

\paragraph{Why diffusion cannot prevent the loss.}
A spatially constant upper bound would have to decrease even where the catalyst is nearly exhausted. Instead take
\[
 \phi(u)=\frac{u^5}{1+u^4},\qquad
 W=A\left[s^{-3}+2A^2\left(s^{-8}\phi(sx)-\frac{x^2}{2s^7}\right)\right].
\]
The correction is small in value, but its curvature redistributes the loss. Since $0\le\phi(u)\le u$ and $\phi'\ge0$, we have $A/(2s^3)<W\le2A/s^3$ and $W_s\ge-4A/s^4$. Also $W_x(s,0)=0$ and $W_x(s,1)\ge0$ because $\phi'(s)\ge1$ for $s\ge1$.

At a first contact from below, $B\le W$ holds throughout the preceding interval, so both flux estimates apply. The positive curvature occurs only where catalyst remains. Indeed
\[
 \phi''(u)=\frac{4u^3(5-3u^4)}{(1+u^4)^3},\qquad
 s\phi''(sx)\le180s^4z ,
\]
using $z\ge x^3/9$ on $u^4\le2$ and the sign elsewhere. At contact $B=W$, and in the $s$ variable the right side tested on $W$ satisfies
\begin{align*}
 \frac{4s^3}{A^2}(W_{xx}-F+4G)
 &\le \frac{8A}{s^4}(s\phi''(sx)-1)+\frac{2A}{5s^4}-4000s^3zW\\
 &\le (1440-2000)Az-\frac{38A}{5s^4}<W_s .
\end{align*}
This contradicts the first-contact inequality, including at either reflecting endpoint. Initially $W>A/2$, so the estimate holds for all time.

For clarity, the comparison also works directly for mild solutions. On the closed cylinder up to a putative first contact, approximate the continuous mobile forcing uniformly by finite cosine sums with continuous time coefficients. Each mode of frequency $n\pi$ evolves by convolution with $\exp(-n^2\pi^2t)$. The resulting classical solutions with the same constant initial value converge uniformly by the maximum principle. If contact occurred, maxima of the approximating solutions minus the barrier would tend to zero. A subsequence of maximizing points would converge to a contact at positive time. There the limiting forcing would be at least $W_t-W_{xx}$ by the classical maximum test and the outward derivative signs, contradicting the strict inequality above.
\end{proof}

The small amplitude makes the separation of fluxes explicit. No optimization of the constant is intended. For fixed $x>0$, the bound on $z$ also gives $C(t,x)\to0$. Conservation therefore forces $\av Y\to2M_0$. The immobile product retains the charge as the reaction that could release it shuts down.
\Needspace{28\baselineskip}
\subsection{Extinction with constant rates and positive initial floors}\label{constant}
Is the zero in the rate field essential? Replacing $A^2x^4$ by an unchanged catalyst at that concentration makes the rates constant but leaves a vanishing seed. We now remove both degeneracies. Two concentrations can each have a positive lower bound and still be nearly equal on a small part of the domain. The result depends only on the distribution of that difference and a heat mixing estimate, with no restriction on the shape of its level sets.

\begin{thm}[Extinction from a conserved difference]\label{six}
Let $0\le a\le1$ be continuous on the closure of a smooth bounded connected domain. Suppose for some $\rho>0$ and all sufficiently small $h>0$,
\[
 \mu\{h\le a\le 2h\}\ge\rho h^{1/2}.
\]
Only $B$ diffuses, with any fixed positive diffusivity. Use the following pairs, with the indicated constant rate in \emph{both} directions, where $\epsilon=A^2$.
\[
\begin{array}{ll@{\qquad}ll}
 B+C\rightleftharpoons 2Y+C&K/\epsilon&
 Y+Z+E\rightleftharpoons 2B+E&L/\epsilon\\
 E+D\rightleftharpoons 8B&1/\epsilon&
 C+E\rightleftharpoons8B+E&3/(2\epsilon)\\
 C+2D\rightleftharpoons8B+2D&1/\epsilon^2
\end{array}
\]
Start $(B,Y,Z,C,E,D)$ at $(A,A,1,\epsilon,\epsilon,\epsilon(1+a))$.
For $L\ge12$, sufficiently large fixed $K$ and then sufficiently small fixed $A>0$, the solution is global and bounded, all species are positive at every finite time, and
\[
 \|B(t)\|_\infty=O((1+t)^{-3/4}).
\]
The full solution converges uniformly to a boundary equilibrium, although the class has a uniformly positive compatible equilibrium. In particular even smooth data with a common positive floor can lose persistence under constant detailed-balanced kinetics.
\end{thm}

For smooth examples take $a=x^2$ on the unit interval or the square of a suitably scaled Cartesian coordinate through an interior ball.

\paragraph{How can a shrinking region drain the whole pool?}
Consider a site where $a>0$ is small. Two reactions exchange material with the mobile pool. The other three determine how long this exchange can continue. Write $T=1+t$.
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item \emph{Uptake.} In the first pair, $C$ catalyzes conversion of mobile $B$ into immobile $Y$. The reverse flux depends quadratically on $Y$.
\item \emph{Early return.} In the second pair, $Y$ combines with $Z$ to regenerate $B$. Since $Z$ stays close to one, this removes $Y$ at a rate proportional to $EY$. Keeping $Y$ small limits the quadratic return through the first pair. Once $E$ becomes scarce, $Y$ cannot diffuse to another site to react.
\item \emph{The conserved difference.} The third pair removes equal amounts of $D$ and $E$. Their difference $\epsilon a$ becomes comparable to the remaining concentrations at time of order $a^{-1}$. Thereafter $D$ approaches $\epsilon a$ as $E$ falls away.
\item \emph{Early loss of catalyst.} The fourth pair removes $C$ at a rate proportional to $E C$. The coefficient $3/2$ gives a survival factor of order $(T^{-1}+a)^{3/2}$ from this pair.
\item \emph{Late loss of catalyst.} The fifth pair removes $C$ at a rate proportional to $D^2 C$. Once $D$ is close to $\epsilon a$, the factor $\epsilon^{-2}$ in the rate leaves a loss coefficient close to $a^2$. Uptake can thus continue until times of order $a^{-2}$.
\end{enumerate}

Put $c=C/\epsilon$. On the band $T^{-1/2}\le a\le 2T^{-1/2}$ the proof gives a lower bound for $c$ of order $T^{-3/4}$. Multiplying this bound by the volume of the band gives
\[
 \av c\ \ge\ \underbrace{\rho T^{-1/4}}_{\text{band volume}}
                 \ \underbrace{k_1 T^{-3/4}}_{\text{catalyst level}}
          \ =\ \rho k_1/T
\]
for some $k_1>0$ at large times. On the unit interval with $a=x^2$, the band runs from $x=T^{-1/4}$ to $x=\sqrt2\,T^{-1/4}$. The integral of $1/T$ diverges. Diffusion keeps $B$ close enough to its spatial mean that the shrinking band can draw on the whole pool. The proof must still control the return flux. The high order $8B$ helps here because the proposed bound $B=O(T^{-3/4})$ makes the reverse terms involving $B^8$ of order $T^{-6}$.

\begin{proof}
The unit state balances every pair. The independent laws are the local difference and the global mean of $B+Y/2+3Z/2+8C+4(E+D)$, as is seen by annihilating the five increments. At equilibrium choose $B=r$, $Y=\sqrt r$, $Z=r^{3/2}$, $C=r^8$, $D-E=\epsilon a$ and $DE=r^8$. The total increases continuously and strictly from $4\epsilon\av a$ to infinity, so the given total determines $r>0$. Compactness gives positive floors.

Write $T=1+t$, $(B,Y,Z,C,E,D)=(Ab,Ay,z,\epsilon c,\epsilon e,\epsilon d)$, $d=e+a$. Here $e$ denotes the scaled concentration of $E$, and we write $\exp$ for the exponential function. All five independent scaled fields start at one. With $\kappa$ the diffusivity put
\[
 f=Kc(b-Ay^2),\quad l=Le(yz-Ab^2),\quad
 g=ed-A^4 b^8,\quad j=(3e/2+d^2)(c-A^6 b^8).
\]
Direct substitution gives
\[
 b_t=\kappa\Delta b-f+2l+8A(g+j),\quad
 y_t=2f-l,\quad z_t=-Al,\quad e_t=-g,\quad c_t=-j.
\]
Local existence and continuation while bounded follow from the integral equations. Quasipositivity preserves nonnegativity, and bounded loss coefficients preserve strict positivity of all six fields on every bounded finite interval.

\paragraph{Two time scales for the immobile species.}
Work on any initial interval with $b\le 2MT^{-3/4}$, $1/2\le z\le2$, where $M\ge1$. In the following inequalities constants are independent of $M,A$ and the interval, provided $A(2M)^8\le1$. We fix $L\ge12$, then choose $K$, a time $T_0$ for the late estimates, the prefactor $M$ and finally the amplitude $A$. Let $p'=-p(p+a)$, $p(0)=1$. Then
\[
 p=\frac{a}{(1+a)\exp(at)-1},\qquad
 p\le e\le p+C_*T^{-2},\qquad p\le C_* T^{-1}\exp(-at/2)
\]
with $p=1/T$ at $a=0$. Indeed $2p+a\ge2/T$ by $\coth v\ge1/v$ and $\log(1+a)\le a$. Multiplying the difference equation by $T^2$ gives the upper error bound since $A^4 b^8\le T^{-6}$. The final estimate follows from the formula, separating $at\le1$ and $at>1$.

Put $R=T^{-1}+a$. There are constants $k_0,C_*>0$, independent also of $K,L$, such that
\[
 k_0 R^{3/2}\exp(-2a^2t)\le c\le
 C_*\big(R^{3/2}\exp(-a^2t/2)+T^{-6}\big).
\]
Indeed
$\exp(-\int_0^t p)=a/(1+a-\exp(-at))$ is comparable to $R$ by $1-\exp(-v)\asymp\min(v,1)$, with the continuous convention at zero. Both $\int_0^t(e-p)$ and $\int_0^t e^2$ are bounded. Thus the homogeneous survival factor for $c$ has the stated lower bound and upper bound $C_*R^{3/2}\exp(-a^2t)$. In variation of constants the forcing is the loss coefficient times $A^6b^8\le T^{-6}$. For injection times $u\le t/2$ the survival from $u$ to $t$ is at most $C_*R^{3/2}(1+u)^{3/2}\exp(-a^2t/2)$ by the same formula for $p$. The coefficient is bounded, so integration gives the first upper term. Later injections contribute at most $64T^{-6}$ since the survival-weighted coefficient integrates to at most one.
In particular
\[
 c\le C_*T^{-3/4},\quad a^2c\le C_*T^{-7/4},\quad
 \av c\ge k/T\quad(T\text{ sufficiently large}).
\]
For example $a^{3/2}\exp(-a^2t/2)=O(T^{-3/4})$ for $t\ge1$ by maximizing in $a\sqrt t$, and the extra factor $a^2$ gains $T^{-1}$. The last estimate uses the band $T^{-1/2}\le a\le2T^{-1/2}$ and the lower volume hypothesis. Fix $K$ with $Kk/2>2$.

\paragraph{The product and the return flux.}
We claim $y\le C_* M(T^{-5/4}+a)$, now allowing constants to depend on $K,L$. While $aT\le1$, the formula gives $p\ge1/(\exp(1)T)$ and $c\le C_*T^{-3/2}$. Thus
\[
 y_t+\frac{L}{2\exp(1)T}y\le 2Kcb+LAeb^2\le C_* M T^{-9/4}.
\]
The damping coefficient exceeds $5/4$ after multiplication by $T$, giving the claim there. From $T=1/a$ onward discard the damping. The remaining integral of $cb$ is bounded by a constant times
\[
 M\int_{1/a}^\infty (a^{3/2}\exp(-a^2v/2)+v^{-6})v^{-3/4}\,dv
 \le C_*Ma .
\]
The integral of $Aeb^2$ is $O(Ma^{3/2})$. This proves the claim, including $a=0$ by the first estimate. Consequently
\[
 ey\le C_*MT^{-2},\quad cy^2\le C_*M^2T^{-7/4},\quad
 |z-1|\le C_*AM .
\]
For the last bound integrate $A|l|$ using $e\le C_*/T$. Since $ed=O(T^{-2})$ and $(3e/2+d^2)c=O(T^{-7/4})$, the mobile equation becomes
\[
 b_t=\kappa\Delta b-Kcb+P,\qquad
 |P|\le C_* M T^{-7/4}(T^{-1/4}+AM).
\]
For clarity, $P=KAc y^2+2Le(yz-Ab^2)+8A(g+j)$. The $ey$ term supplies the extra $T^{-1/4}$, the $cy^2$ term costs $AM$ after factoring out $MT^{-7/4}$, and both regeneration terms use $b^8\le(2M)^8T^{-6}$.

\paragraph{From average loss to uniform decay.}
Impose also $\av b\le MT^{-3/4}$ on the same interval. For large $T$ we have
$\|b-\av b\|_\infty\le C_*MT^{-3/2}$.
Indeed the Neumann semigroup on mean-zero functions has sup norm bounded by $C\exp(-\omega t)$ for some $\omega>0$, by the fixed-time positive kernel minimum and iteration. Apply it from $t/2$ to the mean-subtracted equation, using $\|Kcb\|_\infty\le C_*MT^{-3/2}$ and the bound on $P$. Hence at a first equality for the mean at sufficiently large $T$,
\[
 \frac{d}{dt}\av b
 \le -\frac{Kk}{2}MT^{-7/4}
       + C_*MT^{-7/4}(T^{-1/4}+AM)
 < -\tfrac34 MT^{-7/4}.
\]
The right side is strictly below the derivative of the proposed mean ceiling, which precludes contact. The fluctuation estimate independently precludes contact with the upper bound $2MT^{-3/4}$.

Choose first a finite $T_0$ large enough for these strict estimates when $AM$ is sufficiently small. This choice is independent of $M$. The bound on $[1,T_0]$ must allow for an early surge in $b$. While both catalysts are active, the first two pairs can convert one $B$ and two $Z$ into four $B$ via $2Y$ (Appendix~\ref{checks}).

At $A=0$ in the \emph{scaled} equations, $z=1$, $e,c$ satisfy autonomous equations and $(b,y)$ satisfy a linear system with bounded coefficients on $[1,T_0]$ in the $T$ variable. Choose $M$ large enough to give strict slack in both bounds there. The same slack persists for small positive $A$ by the $L^\infty$ contraction of Neumann heat evolution, local Lipschitz continuity of the scaled field jointly in the states and $A$, and Gronwall on that fixed interval. Finally decrease $A$ to satisfy all smallness conditions, including $C_*AM<1/4$ in the estimate for $z$. The first-contact argument and continuation give global bounds.

Finally $e,c,b$ vanish uniformly and $d\to a$. The estimates give $\|f\|_\infty=O(T^{-3/2})$ and $\|l\|_\infty=O(T^{-2})$, so $y,z$ converge uniformly. At $a=0$ the bound on $y$ forces its limit to vanish. At any fixed site with $a>0$ both $e$ and $c$ are time integrable. Since $y_t\ge-(2KAc y+Lez)y$, its limit there is positive. Every flux at the limiting state is zero. Thus the missing species are exactly $B,C,E$ wherever $a>0$, and the limiting state is stationary. In particular the claimed floor at time zero is for a single fixed $A$, with no limit in the preparation.
\end{proof}

The distinction from Theorem~\ref{counter} is measurable in the initial state. Every coordinate and even the compatible target have positive floors. Yet the conserved difference $D-E=\epsilon a(x)$ can approach zero even with a positive lower bound on every rate. Where $D$ and $E$ start nearly equal, the catalyst can persist for a long time.

A quadratic zero of $a$ on an interval gives a band of volume comparable to $h^{1/2}$ at levels $h\le a\le2h$. A linear zero at the boundary gives only order $h$. Raising the power of $D$ in the last pair prolongs uptake at small $a$ and permits a smaller band. We also adjust the return reaction to control the additional time available for recycling.

\begin{cor}[Reaction order and the volume of near coincidences]\label{codim}
In Theorem~\ref{six} make the following changes for integers $k\ge2$, $n\ge k+6$ and $m\ge\lceil2k/3\rceil$.
\begin{itemize}
\item Use $Y+Z+E\rightleftharpoons mB+E$ in the second pair and take $L\ge\max(12,3k)$.
\item Replace $8B$ by $nB$ in the last three pairs. Use rate $\theta/\epsilon$ in the fourth pair with $3k/4\le\theta<k$. Replace $2D$ by $kD$ in the last pair and use rate $\epsilon^{-k}$.
\end{itemize}
The same extinction conclusion holds if
\[
 \mu\{h\le a\le2h\}\ge\rho h^{k-\theta}
\]
for all sufficiently small $h$. If $a$ equals a positive constant times distance to a smooth interior submanifold of codimension $d_0$ raised to power $p_0>0$ in a tubular neighborhood, it suffices that $d_0/p_0\le k-\theta$.
\end{cor}
\begin{proof}
The volume claim follows by integrating in normal coordinates on a compact coordinate patch. The conserved weights in species order are now $(1,1/2,m-1/2,n,n/2,n/2)$. At equilibrium $Z=r^{m-1/2}$ and $C=DE=r^n$. The same strictly increasing total determines $r$. In the scaled equations the second flux becomes $l=Le(yz-A^{m-1}b^m)$ and the mobile source is $-f+ml+nA(g+j)$. Require $A(2M)^{\max(m,n)}\le1$. The two regeneration inputs $A^{n-4}b^n$ and $A^{n-2}b^n$ are bounded by $T^{-3n/4}$. Thus the estimates for $e$ are unchanged.

The loss coefficient for $c$ is $\theta e+d^k$. Since $a^k\le d^k\le 2^{k-1}(a^k+e^k)$ and $\int_0^t e^k$ is uniformly bounded, homogeneous survival is at least a constant times $R^\theta\exp(-2^{k-1}a^kt)$. On $a\in[T^{-1/k},2T^{-1/k}]$ this gives
$\av c\ge c_* T^{-\theta/k}T^{-(k-\theta)/k}=c_*/T$ with $c_*>0$.
For the upper estimate on survival from $u\le t/2$ to $t$ use only $3k/4$ of the exponent $\theta$ in the comparison with $p$ to get
\[
 C_*R^{3k/4}(1+u)^{3k/4}\exp(-a^kt/2).
\]
The time power times $(1+u)^{-3n/4}$ is integrable. Later injections contribute $O(T^{-3n/4})$. Consequently $c\le C_*T^{-3/4}$ and $a^kc\le C_*T^{-7/4}$. The return through the second pair requires a stronger estimate than $y=O(Ma)$ after the switch. While $aT\le1$, the preceding estimate gives $c\le C_*T^{-3k/4}$. Since $3m/4\ge k/2$ and $3(k+1)/4\ge1+k/2$,
\[
 y_t+\frac{\alpha}{T}y\le2Kcb+LA^{m-1}eb^m
 \le C_*M T^{-1-k/2},\qquad \alpha=\frac{L}{2\exp(1)}>k/2 .
\]
Multiplication by $T^\alpha$ gives $y\le C_*MT^{-k/2}$. This covers $a=0$ for all times. For $a>0$ the value at $T=1/a$ is at most $C_*Ma^{k/2}$. Dropping the damping thereafter costs at most a constant times $M$ times
\[
 a^{3k/4}\int_0^\infty \exp(-a^kv/2)v^{-3/4}\,dv
 +\int_{1/a}^\infty(v^{-3(n+1)/4}+v^{-1-3m/4})\,dv
 =O(a^{k/2}).
\]
The first term follows by substituting $a^kv$ and the last uses the lower bound on $m$. Hence
\[
 y\le C_* M(T^{-k/2}+a^{k/2}),\quad
 cy^2\le 2C_*^2 M^2(cT^{-k}+ca^k)=O(M^2T^{-7/4}).
\]
Also $ey=O(MT^{-2})$ since $k/2\ge1$ and $ae=O(T^{-2})$. The reverse input $A^{m-1}eb^m$ is $O(AM^m T^{-1-3m/4})$ and, retaining its full amplitude, is $O(AM^2T^{-5/2})$ because $m\ge2$ and $AM\le1$. These are the estimates needed for $z$, the mobile remainder and the mean comparison. The same continuation and convergence arguments apply.
\end{proof}

For example, $k=4$, $\theta=3$, $m=3$ and $n=10$ allow a quadratic zero transverse to a curve in three dimensions or linear growth away from a flat boundary. These are volume reactions near a set of small conserved difference. No singular surface reaction is being approximated.
\section[Transfer networks]{Transfer networks and explicit decay rates}\label{transfer}
Theorem~\ref{six} rules out a general implication from activation to mobile persistence even with positive initial floors. Which reaction structures restore it? We give one answer for catalyzed transfers. The key is to compare the powers of concentrations that enter the reaction rates. We then give an explicit exponential bound when a reservoir fixes the target.
\Needspace{15\baselineskip}
\begin{thm}[Descending reaction orders]\label{orders}
Group reactions into layers. In layer $\ell$ the same catalyst complex $C_\ell$ appears unchanged on both sides of every transfer
\[
C_\ell+p_\ell n_i X_i\longrightarrow C_\ell+p_\ell n_j X_j
\]
Here $p_\ell$ and $n_i$ are positive integers. We call $n_i$ the \emph{order} of species $X_i$. It stays fixed across layers, while $p_\ell$ depends on the layer. We allow a reservoir $X_0=\varnothing$ at unit activity to represent exchange with an external bath. Only physical species $X_i$ with $i\ge1$ count in the minimum active order below. Assume that the fluxes $J_e=k_e r^{\alpha_e}$ balance at every vertex within each layer separately.

Given a common initial box, the two seeding conditions imply \cond{Tail} if every species whose order exceeds the minimum active order is mobile. Lemma~\ref{controlled} gives a second sufficient condition. Consequently the seeding conditions and \cond{Emerg} suffice for uniform attraction, and are necessary when targets have uniformly tight active lower tails. For fixed active partition, fixed charges and local laws, the test reduces to \cond{SM} and \cond{SI}. In particular, under the stated mobility condition, each bounded preparation converges to its compatible equilibrium on its active support.
\end{thm}
In the uptake pair $C+B\rightleftharpoons C+2Y$ of Theorem~\ref{counter}, $B$ has order one and diffuses, but $Y$ has order two and stays where it forms. The higher order thus lacks the mobility used below. The pair $C\rightleftharpoons4B$ would also require a different order for $B$.

In Section~1 both layers have catalyst $C$. The cycle transfers $\varnothing\to A\to B\to\varnothing$, and the pair $C\rightleftharpoons 2C$ transfers $\varnothing\rightleftharpoons C$ after removing the common catalyst. The example $A+B\rightleftharpoons 2B$ in Section~4 has one layer with catalyst $B$ and $n_A=n_B=p_1=1$.
\begin{proof} Write $x_i=s_i^{n_i}$ for the activity of species $i$, suppressing the spatial argument, and set $x_0=1$. On a common ceiling $x_i=K\ge1$ containing the initial box, incoming powers are at most $K^{p_\ell}$ and balance gives nonpositive net change. Thus the corresponding rectangle is invariant. Disabled catalyst layers vanish. Within enabled layers active sources cannot send to inactive destinations and balance removes crossings in reverse, so layer balance survives restriction.

For a common activity threshold $0<z<1$, define the deficit
\[
F_z=\int\sum_{i\ {\rm active}}\frac{r_i}{n_i}(z^{1/n_i}-s_i)_+ .
\]
A common activity cutoff makes $F_z$ nonincreasing. Dividing by $z^{1/N}$ isolates the highest remaining order $N$. A common concentration cutoff can fail, as shown after Lemma~\ref{controlled}.

In the mass-action model, inactive concentrations vanish and $x_0=1$. At each site let $A_z$ consist of the active species with $x_i<z$. In the reaction part of the derivative, differentiating $s_i=u_i/r_i$ cancels $r_i$, and the transfer stoichiometry cancels $n_i$. An edge leaving $A_z$ carries a power at most $z^{p_\ell}$, while an entering edge carries at least that much. Thus the local contribution of layer $\ell$ is at most
\[
 p_\ell s^{C_\ell}z^{p_\ell}
 \left(\sum_{e:A_z\to A_z^c}J_e-\sum_{e:A_z^c\to A_z}J_e\right)=0
\]
by vertex balance. Diffusion also contributes nonpositively by convexity. Precisely, average over a common smooth density of thresholds supported inside $(0,1)$, use the smooth scalar chain rules of Section~\ref{active} and pass to point masses by continuity.

\emph{Descending through the orders.} At a fixed positive restart $t_*$ let $N$ be the largest remaining order. Initially none has been removed. \cond{Act} implies uniformly
\[
F_z(t_*)/z^{1/N}\le
\sum_{n_i\le N}(r_i/n_i)z^{1/n_i-1/N}
\mu\{i\text{ active},\ s_i(t_*)<z^{1/n_i}\}\longrightarrow0 .
\]
Each site with $n_i=N$ and $s_i<z^{1/N}/2$ costs at least $r_i z^{1/N}/(2N)$. Hence the group has tight late tails. For each mobile member this bounds the mean below uniformly. One time unit later bounded loss gives
$u_i(t+1,x)\ge e^{-L}\min_{y,z\in\overline\Omega} p_{d_i}(1;y,z)\bar u_i(t)$
using the positive Neumann kernel minimum over both variables. If $N$ is the minimum order, the tail estimate completes the argument. Otherwise every species of order $N$ is mobile. Once they all have a uniform positive floor, their deficits vanish for sufficiently small $z$. We keep their reaction edges, since these still affect the other species, and repeat at the next restart using \cond{Act}.

For varying supports, descend through all possible orders. When estimating order $N$, we need higher-order floors only for preparations in which order $N$ is present. All higher active species in those preparations are mobile by hypothesis. Theorem~\ref{charges} and Lemma~\ref{activation} now give the claims. For a single preparation, apply positivity at time $\tau/2$ to control $[\tau,T]$. Immobile concentrations retain a fixed fraction through the window and mobile means at that earlier time give heat floors. Hence \cond{SM} and \cond{SI} hold. \end{proof}

\emph{Scope of the descent.} For nonnegative concentrations in balanced layers, the weak truncation inequality and the one-unit heat bound for higher orders suffice for $\cond{Act}\Rightarrow\cond{Tail}$ (Appendix~\ref{scope}). Only active vertices contribute to $F_z$, but the edge estimate holds on the full cut $\{i:x_i<z\}$ even when the ground vertex belongs to it or inactive species have positive concentrations.

\begin{lem}[Restart from controlled species]\label{controlled}
Suppose \cond{Act} holds and a set of active pairs $(x,i)$, where $x$ denotes a site and $i$ a species, has uniformly tight late lower tails. Assign indicator value one to each selected pair and zero to all other entries. If the indicators satisfy \cond{SM} and \cond{SI} on the original lists, then \cond{Tail} holds. For a fixed partition and fixed indicators it suffices that support closure of the entries with indicator one fills the lists. For transfers on a fixed partition it even suffices to reach all mobiles.
\end{lem}
\begin{proof}
At any sufficiently late restart, outside arbitrarily small volume every selected entry exceeds a common positive threshold. Thus \cond{SM} holds uniformly on the actual restarts by multiplying the margin for the indicators by the threshold (at most one) after subtracting the discarded volume. For \cond{SI}, first choose the volume tolerance, then a floor for selected entries. Wherever every purely immobile siphon contains a selected entry the actual minimum exceeds that floor off the exception. The failure set of this condition has uniformly zero volume by \cond{SI} for indicators. Lemma~\ref{activation} at unit delay now proves \cond{Tail}. For fixed indicators filling the list, any violation of \cond{SM} would give a sitewise choice of empty siphons with common mobile part almost everywhere, preventing those mobiles from ever appearing. Failure of \cond{SI} similarly blocks immobile production on positive volume.

To reach only the mobiles use the fixed finite witness derivations directly. Each spread has a positive-volume witness. Discard less than half the smallest witness volume for tiny rates and small values of selected entries, then propagate as in Lemma~\ref{activation}. This gives late mobile floors and Theorem~\ref{reduce} applies. For transfers there is also a direct argument. Freeze at one fixed late time the sitewise minimum of one, mobile activity floors and all immobile activities $x_i$. Incoming powers dominate at each lower face, preserving this bound for the local ODE for immobile species on a common full-measure set. \cond{Act} makes its lower tails tight.
\end{proof}

\paragraph{Example. Reversing the mobility assignment.}
For $3C\rightleftharpoons2A\rightleftharpoons B$ everywhere enabled with all species active, the descending argument works with $C,A$ mobile. If $C$ is immobile, the first deficit estimate still controls the low concentrations of $C$. This is enough to restart the sequence $C\to A\to B$ in support notation, for any mobility assignment. The first source at $(c,a,b)=(z,0,0)$ is $2z^3$ for $A$, zero for $B$ at unit rates. A second propagation step matters. When $C$ is immobile, heat smoothing cannot give it a uniform pointwise floor, so we cannot drop its term from $F_z$. Descending directly from order three to order two would divide this term by $z^{1/2}$, leaving the divergent factor $z^{1/3-1/2}$, which \cond{Act} alone cannot absorb.

\paragraph{Why the activity threshold matters.}
In the unit-rate pair $2A\rightleftharpoons B$ consider $(a,b)=(2z,z)$ with $0<z<1/4$. A concentration threshold of $3z/2$ selects only $B$. Yet $B$ is being consumed at net rate $z-4z^2>0$, so its deficit grows. Even allowing for reaction dissipation cannot repair this particular estimate uniformly. Dividing the growth rate of the deficit by the threshold and then by the reaction dissipation gives
\[
\frac{z-4z^2}{(3z/2)(2z-\sqrt z)^2}\sim\frac2{3z}.
\]
Thus no constant multiple of the dissipation bounds this normalized growth throughout the box. This calculation does not establish that these states are accessible in one fixed class. Now compare the activities $a^2=4z^2$ and $b=z$. A threshold between them selects $A$, which the same reaction is producing. Its deficit decreases, exactly the sign needed in Theorem~\ref{orders}.

\subsection{A reaction-field test beyond transfers}\label{graded}
The descent in Theorem~\ref{orders} uses the sign of the total reaction contribution below each activity threshold. We can test this sign directly on the reaction field, even when individual reactions change several species at once.

\begin{thm}[Ordered cuts]\label{cuts}
Choose positive integer orders $n_i$, put $x_i=(u_i/r_i)^{n_i}$ and take a common ceiling $K\ge1$ for initial activities. Suppose at $x_i=K$ with all other activities at most $K$ one has $R_i\le0$. On each active face require, for every subset $S$ strictly separated below its complement by a threshold $0<z<1$,
\[
 \sum_{i\in S} R_i(x_{\rm site},u)/n_i\ge0
 \quad\text{whenever}\quad x_i<z\ (i\in S),\quad x_i>z\ (i\notin S)
\]
on the activity box, testing only active indices. Then the conclusions of Theorem~\ref{orders} under its order and mobility hypothesis hold without any layer assumption. For finitely many rate vectors these are finite real polynomial sign tests. The cut condition is also necessary for the pointwise reaction contribution to every such strict-threshold deficit to be nonpositive.
\end{thm}
\begin{proof}
The ceiling condition gives the invariant rectangle. Off threshold equalities the reaction derivative of the local deficit is exactly the negative displayed sum. Averaging in $z$ removes ties and diffusion contributes nonpositively by convexity. The order descent in Theorem~\ref{orders} now applies verbatim, since every later use of the kinetics there needs only bounded loss and the monotone deficits.
\end{proof}

\paragraph{Arbitrary nonlinear perturbations of a mixing network.}
Sufficiently strong pairwise mixing can offset a nonlinear reaction field at every lower cut. To see this, take any subnetwork complex-balanced at $r$ preserving $\sum_i u_i/n_i$ whose normalized monomials are polynomials in the activities (each exponent in coordinate $i$ is divisible by $n_i$). Its field vanishes on the diagonal $x_i=s$ since each increment preserves weighted degree. Let $C$ bound the Lipschitz constants of every weighted subset sum of that field in the maximum norm of the activity coordinates $x\in[0,K]^d$. Add every pair $n_iX_i\rightleftharpoons n_jX_j$ with equal reference flux $k>C$ in both directions. At a nontrivial lower cut the added inflow in weighted units is at least $k(\max x_i-\min x_i)$ by the extreme pair alone. The previous field costs at most $C(\max x_i-\min x_i)$ by comparison with a constant vector. This also bounds the complement of a maximizing singleton even at ties, giving the ceiling by conservation. The full list is active wherever any species is active. For $n_i=1$ this construction accommodates every balanced mass-preserving network in molecule counts, for example $X_1+X_2\rightleftharpoons2X_3$, with any choice of mobile species. The mixing strength is chosen for the specified initial box.

\subsection{An exponential rate from cuts in the reaction graph}\label{grounded}
When the catalysts evolve independently and a reservoir fixes the target, cuts in the reaction graph give an explicit exponential rate.
Let mobile concentrations $s_i$ have reference one and stay in $[0,1]$, with $s_0=1$ for the empty reservoir. Independent immobile catalysts obey $c_a'=\gamma_a c_a(1-c_a)$ in the same box. In layer $\ell$ transfer $p_\ell X_i\to p_\ell X_j$ with a common unchanged catalyst complex. Its flux is $w_e s_i^{p_\ell}$ with $w_e=J_e(x)\prod_a c_a^{m_{\ell a}}$, where $J$ balances at each vertex per layer. Count directed edges separately and omit loops. Assume at least one mobile vertex and one edge.

The reservoir is a \emph{grounded} vertex because its deviation from one is always zero. A cut separates a nonempty group of mobile vertices from the rest of the graph, including the reservoir. If little reaction weight crosses a cut, initially depleted pools inside it can be slow to refill.

\begin{thm}[Grounded graph estimate]\label{rate}
Allow all initial mobile profiles for each catalyst preparation. Uniform $L^1$ recovery of the mobile vector to one is equivalent to a positive uniform lower bound on the initial spatially integrated weight $\sum_{e\in\partial S}\av{w_e(0)}$ for every nonempty subset $S$ of mobile vertices. Here $\partial S$ consists of the edges crossing the cut in either direction. In that case the combined root mean square error decays exponentially with the explicit bound below.
\end{thm}
\begin{proof}
Balance gives the upper face sign and quasipositivity the lower. If a cut weight tends to zero, fix its subset along a subsequence and start those pools empty. Their total at time $T$ is bounded by $Tp_{\max} e^{\Gamma T}$ times the initial cut weight, where $\Gamma=\max_\ell\sum_a m_{\ell a}\gamma_a$, since internal transfers cancel. This precludes uniform recovery.

Conversely write $2V=\sum_i\|1-s_i\|_2^2$, $P_p(x)=x^{p+1}/(p+1)$ and $B_p(y,x)=P_p(y)-P_p(x)-x^p(y-x)$. Balance cancels potential differences, so
\[
 -V'=D_d+D_r=\sum_i d_i\|\nabla s_i\|_2^2+
 \sum_{e:i\to j}p_\ell\av{w_e B_{p_\ell}(s_j,s_i)} .
\]
The reservoir contributes zero deviation. For $R=(p_{\max}+1)/2$, $a=(p+1)/2$ and $x,y\in[0,1]$,
\[
 (p+1)B_p(y,x)\ge(y^a-x^a)^2\ge(a/R)^2(y^R-x^R)^2.
\]
The first follows by expanding and using $t^a\ge1+a(t-1)$ at $t=y/x$, extending by continuity. The second follows by comparing derivatives. Put $v_i=1-s_i^R$, $w_e^0=w_e(0)$,
\[
 \alpha=\min_\ell\frac{p_\ell(p_\ell+1)}{(p_{\max}+1)^2},\quad
 A=\frac{R^2 C_P}{d_{\min}},\quad W_*=\max_{i\ne0}\left\|\sum_{e\ni i} w_e^0\right\|_\infty .
\]
Here $e\ni i$ includes edges entering or leaving vertex $i$. Monotonicity of catalysts and Poincar\'e give $D_r\ge\alpha\sum_e\av{w_e^0(v_i-v_j)^2}$ and $\sum_i\var(v_i)\le A D_d$. Define
\[
 g=\min_{z_0=0,\ \sum_{i\ne0}z_i^2=1}\sum_{e:i\to j}\av{w_e^0}(z_i-z_j)^2.
\]
With minimum cut $\chi>0$, $n$ mobiles and $m$ edges, grow a tree from zero using edges of weight at least $\chi/m$. Indeed, until the tree spans all vertices, at most $m$ edges share a total weight of at least $\chi$ across its cut. Cauchy--Schwarz on each path of length at most $n$ gives $g\ge\chi/(mn^2)$. Splitting each mean difference into the actual difference and two fluctuations, then squaring and integrating, gives
\[
 g\sum_i\bar v_i^2\le2D_r/\alpha+4W_*\sum_i\var(v_i).
\]
Since $1-s_i\le v_i$, this proves
\[
 2V\le C(D_d+D_r),\qquad
 C=\max\{A(1+4W_*/g),\,2/(\alpha g)\}.
\]
Hence $\sqrt{2V(t)}\le e^{-t/C}\sqrt{2V(0)}$. The final-interval smoothing argument of Example~\ref{core} gives spatial recovery as well.
\end{proof}

\paragraph{Interpreting the bound.}
Here $C$ has units of time and $g,W_*$ of inverse time. The bound is conservative. For the unit cycle of Section~1 with constant unit catalyst and diffusivities on the unit interval it gives $C=4$, while the quadratic alone gives norm rate $1/2$. As the catalysts grow, the graph weights increase or stay fixed. A weak link at time zero may therefore be much stronger later. Recomputing the bound at time $\tau$ gives the deadline $\tau+C(\tau)\log(1/\epsilon)$ for fractional tolerance $\epsilon$, since $V$ cannot increase while we wait. One can take the best of these guarantees, including $\tau=0$. Whole-state uniform recovery additionally requires tight positive tails $\sup_f\mu\{0<c_{a,0}\le\delta\}\to0$ for each catalyst. Split the logistic formula at $\delta$ for sufficiency and use $c_a(t)\le e^{\gamma_a t}c_{a,0}$ for necessity.
\subsection{A quantitative test for coupled mobile and immobile species}\label{gap}
Theorem~\ref{rate} treats independently evolving catalysts. When mobile and immobile species react with one another, two tests decide whether a uniform entropy gap holds on a positive concentration box. Can a perturbation of the immobile species relax arbitrarily slowly at some sites? Which constant mobile perturbations remain detectable after the immobile concentrations adjust optimally at each site? These tests extend the entropy method for diffusing complex-balanced systems \cite{dft}.

Use the full active list, allowing rates to vanish. Weight each reaction increment by the square root of its equilibrium flux. Let $M$ and $I$ index the mobile and immobile species. Split the weighted reaction matrix $R_x$ into the corresponding column blocks $F_x$ and $N_x$, so that
\[
 R_x v=(\sqrt{J_e(x)}\,\nu_e\cdot v)_e=F_x v_M+N_x v_I .
\]
Write $P_x$ for orthogonal projection onto the range of $N_x$ and set
\[
 \mathsf{S}=\int F_x^\top(1-P_x)F_x\dd,\qquad
 \sigma_{\rm loc}=\mathop{\rm ess\,inf}_x\ \inf_{\substack{y\perp\ker N_x\\|y|=1}}|N_xy|,
 \qquad \gamma_{\rm mob}=\inf_{\substack{b\perp\ker \mathsf{S}\\|b|=1}} b^\top \mathsf{S} b .
\]
Use $+\infty$ for an empty infimum and zero for its reciprocal. The first test, $\sigma_{\rm loc}$, measures the weakest local response to a unit perturbation of the immobile species orthogonal to $\ker N_x$. The second, $\gamma_{\rm mob}$, measures the least remaining quadratic cost of a unit mobile perturbation orthogonal to $\ker \mathsf{S}$, after the immobile species adjust at each site. Least squares gives
$b^\top \mathsf{S} b=\int\min_{y\in\R^I}|F_xb+N_xy|^2\dd$. The minimization eliminates the immobile variables at each site. Thus $\mathsf{S}$ averages the resulting Schur complements and $\ker \mathsf{S}=\mathcal{T}$. All projections are measurable, for example by regularizing the inverse Gram matrix and taking limits. Let $\mathcal K$ be the space of square-integrable weights with constant mobiles and $R_xv(x)=0$ almost everywhere.

\begin{thm}[Two tests for a uniform entropy gap]\label{twogap}
Fix the domain, positive mobile diffusivities, reference and complexes, and allow a family of uniformly bounded rates balanced at that reference. On any box $0<l\le u_i,q_i\le U$ containing $r$ in its interior, the inequality
$D(u)\ge\Lambda H_q(u)$ holds with a common $\Lambda>0$ for every compatible profile and its selected target if and only if both $\sigma_{\rm loc}$ and $\gamma_{\rm mob}$ have common positive lower bounds. The inequality concerns all profiles in the box, not only those reached at late times by a given solution.
\end{thm}
\begin{proof}
Let $v=\log(u/q)$, $m=\av{v_M}$, $B_*=\mathop{\rm ess\,sup}\|F_x\|$, $X=\|R_xv\|_2$ and $Y=\|v_M-m\|_2$. Project $m$ onto $\ker \mathsf{S}$ to get $b$. Pointwise least squares and the definition of $\gamma_{\rm mob}$ give
\[
 |m-b|\le\gamma_{\rm mob}^{-1/2}(X+B_*Y),\qquad
 \|v_M-b\|_2\le W:=Y+\gamma_{\rm mob}^{-1/2}(X+B_*Y).
\]
Correct $v_I$ by the minimum-norm solution of $N_x h=-(F_x b+N_xv_I)$. It exists almost everywhere and has norm in $L^2$ at most $\sigma_{\rm loc}^{-1}(X+B_*W)$. Hence
\[
 \dist(v,\mathcal K)\le W+\sigma_{\rm loc}^{-1}(X+B_*W).
\]
For $c_0$ the minimum of all normalized square-root monomials on the box, $X\le 2\sqrt D/c_0$ by the mean value theorem for the exponential and edge equality at $q$. Since $q_M$ is constant, $Y\le\sqrt{C_P/(l\min_{i\in M}d_i)}\sqrt D$ by Poincar\'e, with $Y=0$ for empty $M$. Compatibility gives $u-q\perp\mathcal K$ by the lift decomposition. Thus
\[
 l\|v\|_2^2\le\int (u-q)\cdot v\dd
 \le U\|v\|_2\dist(v,\mathcal K),\qquad H_q(u)\le U\|v\|_2^2 .
\]
These formulas give an explicit $\Lambda$ by substitution. Together with \eqref{budget} they give exponential decay while the trajectory and target stay in the box.

For necessity work at $q=r$, in the equivalent norm with weights $r_i$. For any bounded field $v$ with constant mobiles subtract its weighted orthogonal projection onto $\mathcal K$, obtaining $v'$. This is bounded for each rate field. Indeed $\mathcal K$ is the sum of the pointwise kernels of $N_x$ and a finite-dimensional space of lifts, all chosen bounded using the finitely many enabled types. First project off the local kernels and then onto the remaining projected lifts. The profiles $u_i=r_i(1+\delta v'_i)$ are compatible and in the box for small $\delta$. Divide the inequality by $\delta^2$ and let $\delta\to0$. Taylor expansion gives
\[
 \tfrac14\|R_xv\|_2^2\ge\tfrac{\Lambda}{2}\|v'\|_{L^2(r)}^2 .
\]
For any unit $b\perp\ker \mathsf{S}$ choose a bounded pointwise minimizer for the least squares problem up to vanishing integrated error, by truncating the measurable minimum-norm minimizer radially. The residual is dominated by $|F_x b|$ by convexity. The mobile distance alone is at least one in the unweighted norm, giving a uniform lower bound on $\gamma_{\rm mob}$.

If the local bound fails, take a positive-measure set with a measurable unit direction perpendicular to $\ker N_x$ and image norm less than an arbitrarily small $\eta$. Such directions follow by projecting and normalizing a countable dense list. Take a positive-measure subset small enough that the $L^2$ mass there of an orthonormal basis of the finite lift complement in the unweighted norm sums in squares to less than $1/2$. This uses nonatomicity and is done separately for each network. Restrict the direction to this subset, normalize in $L^2$ and append zero mobiles. It is orthogonal to the local kernels and its squared projection on the remaining lifts is at most $1/2$ by Cauchy--Schwarz. The preceding Taylor inequality now contradicts $\eta\downarrow0$.
\end{proof}

\begin{remark}[Coupled bulk and surface reactions]\label{bulk-surface}
A species may diffuse through a volume, move along a membrane or remain fixed at a reaction site. A reaction on the membrane can couple all three through the trace of the bulk concentration. Consider finitely many connected smooth bulk or closed surface components with their own volume or area measures. Give each transported species on each connected component one coordinate. At a reaction site read its value locally or by the bulk trace, and read strictly immobile coordinates only on the stratum carrying them. Use physical measures, counting the reaction flux once on its reaction stratum with its signed stoichiometric increments in the weak balances of all participating pools. Assume the diffusion forms have constants as kernels, with Poincar\'e and, where needed, bounded $H^1$ traces. For volume--surface examples of coupled entropy estimates see \cite{surface}.

A linear weight annihilates each diffusion and reaction direction separately exactly when it is constant on each transported component and belongs to the above local kernels after substituting the incident mobile weights. Indeed testing diffusion against the weight itself forces zero tangential or bulk gradient. Testing arbitrary localized edge fluxes gives the remaining pointwise equations, and the converse follows by integration. Thus lateral diffusion replaces pointwise weights by one unknown per connected sheet. Exchange through a common bulk coordinate can tie several such unknowns together. Separate sheets need not carry separately conserved totals.

More precisely, stack all component constants in $b$ and include the incidence maps in $F_x$. Sum the matrix integrals over reaction strata. The sufficiency proof of Theorem~\ref{twogap} applies to any compatible positive box with a stationary edge-equal target and the corresponding entropy inequality. The error in replacing transported log ratios by their component means is bounded in the state and reaction norms by Poincar\'e and
$\|v-\bar v\|_{L^2(\Sigma)}\le C_{\rm tr}(1+C_P)^{1/2}\|\nabla v\|_{L^2(\Omega)}$
for a bulk trace. Component measures give fixed norm equivalence factors on the constants. These are the only changes to the two distance estimates. This is a statement about conservation and coercivity. Existence and the entropy identity for a particular interface evolution require separate analysis.
\end{remark}
\section[Catalyst placement]{Optimal catalyst placement at fixed coverage}\label{placement}
The graph estimate in Theorem~\ref{rate} gives the same weight to a single catalyst patch and to several patches of the same total volume and local activity. A diffusing molecule can take very different times to reach them. What does the arrangement cost in recovery time?

Here we fix the coverage, choose the layout and test it against the least favorable initial profile. Section~\ref{projection} reverses the order. We fix a profile that passes the shrinking-patch test of Theorem~\ref{charges}, such as the cosine in Section~\ref{emerging}, and maximize the remaining error over layouts of arbitrarily small positive coverage.

Consider $A+C\rightleftharpoons B+C$ on a reflecting interval of length $L$. Both mobile diffusivities are $D$, the catalyst is static, and each local exchange rate is $k$ on the patches and zero elsewhere. This effective first-order rate includes the local catalyst concentration. In $\xi=x/L$, $\tau=Dt/L^2$, the half-difference $z=(a-b)/2$ satisfies
\[
 z_\tau=z_{\xi\xi}-\beta\ind_E z,\qquad \beta=2kL^2/D,\qquad |E|=h\in(0,1).
\]
The sum follows pure heat flow. Let $\lambda(E)$ be the lowest Neumann eigenvalue of $-\partial_{\xi\xi}+\beta\ind_E$. By the spectral theorem the exact worst time to reduce the $L^2$ difference norm to a fraction $\epsilon\in(0,1)$ is
\begin{equation}\label{time}
 T_\epsilon(E)=\frac{L^2\log(1/\epsilon)}{D\lambda(E)}.
\end{equation}
A ground state can be scaled into the admissible box around a positive constant. The criterion concerns the norm itself. Nonconstant total concentration has its own heat modes. Here the potential is additive, unlike an indefinite weight multiplying the eigenvalue as in \cite{weight}.

\begin{thm}[Optimal array]\label{array}
Among unions of at most $N\ge1$ intervals of total length $h$, the largest eigenvalue is attained exactly, modulo null sets, by $N$ intervals of length $h/N$ centered at $(j-1/2)/N$, $1\le j\le N$. A single end patch minimizes the eigenvalue. The maximum $\lambda_N$ is the unique root in $(0,\beta)$ of
\begin{equation}\label{phase}
 s(1-h)=2N\arctan\left(\frac p s\tanh\frac{ph}{2N}\right),
 \qquad s=\sqrt\lambda,\quad p=\sqrt{\beta-\lambda}.
\end{equation}
\end{thm}
\begin{proof}
We first recall why the lowest eigenvalue can be found by looking for a positive mode. The Rayleigh minimum is attained by compactness, and a nonnegative minimizer is strictly positive by ODE uniqueness at any zero. Its derivative is continuous across interfaces. Conversely, any positive Neumann mode has nonzero inner product with the minimizer and therefore has the same eigenvalue. Zero energy is impossible, and the constant trial function gives $\lambda<\beta h$ since it cannot be an eigenfunction.

On each piece we can choose the scale of the positive solution independently. Matching logarithmic derivatives then suffices, since we can rescale successive pieces to match the values and hence also the derivatives. For the ground state $u$ put $\rho=u'/u$. We will track a phase that decreases at constant speed in the gaps. Indeed, $\rho(0)=\rho(1)=0$, and $\rho'=p^2-\rho^2$ on patches, $\rho'=-s^2-\rho^2$ elsewhere. Forward comparison with $p\tanh(p\xi)$ gives $\rho<p$ and reflection gives $\rho>-p$.

The phase $\theta=\arctan(\rho/s)$ decreases at speed $s$ in each gap. Since $\theta(0)=\theta(1)=0$ and the gaps have total length $1-h$, the patches must restore a total phase of $s(1-h)$. On a patch $\rho=p\tanh(p(\xi-c))$ for some real $c$. The derivative of $F(v)=\arctan((p/s)\tanh(pv))$ is
\[
 F'(v)=\frac{p^2/s}{\cosh^2(pv)+(p/s)^2\sinh^2(pv)} .
\]
It is even and strictly decreasing for $v>0$. Hence the gain on length $l$ is at most $G(l)=2F(l/2)$, with equality only for $c$ at the patch center. Strict concavity and $G(0)=0$ allow padding with zero lengths to obtain
\[
 s(1-h)\le\sum_jG(l_j)\le N G(h/N).
\]
As $\lambda$ increases from zero to $\beta$, the left side of \eqref{phase} increases and the right side strictly decreases from $N\pi$ to zero. Thus the root bounds $\lambda$ from above. On a half-cell from patch center to gap center, match a positive hyperbolic cosine to a cosine with zero derivative at the far end. Equality in \eqref{phase} gives the matching logarithmic derivatives and $s(1-h)/(2N)<\pi/2$. Reflection produces a positive Neumann eigenfunction on the whole interval, necessarily the ground state. Equality forces identical positive patch lengths with centered phase zeros. The intervening gaps must undo two half-gains, and the end gaps one each. This determines the array.

For the minimum we need a lower bound on the \emph{total} gain. Follow the coordinate
$v=p^{-1}\operatorname{arctanh}(\rho/p)$ from left to right. It starts and ends at zero, rises at unit speed on patches and falls in gaps. Write $[a_j,b_j]$ for the range traversed on patch $j$. The total rise is $\sum_j(b_j-a_j)=h$. In particular $R=\max|v|\le h$, since reaching $R$ or returning from $-R$ requires at least that much rise.

Concavity of $F$ on $[0,\infty)$ makes $F(v)-F'(R)v$ largest there at $v=R$. Subtracting this linear term changes the total rise over all patches by exactly $F'(R)h$, regardless of their positions. The odd function $f(v)=F(v)-F'(R)v$ increases on $[-R,R]$ and decreases on $[R,\infty)$. Its total rise on patches must cover at least $f(R)$, by the same excursion argument. Thus
\[
 \sum_j \bigl[F(b_j)-F(a_j)\bigr]-F'(R)h
 \ge f(R)\ge f(h)=F(h)-F'(R)h .
\]
Consequently $s(1-h)\ge F(h)$. Equality holds for a single patch at the left endpoint, where $v$ rises from zero to $h$ and then falls to zero. Equivalently, match one hyperbolic cosine and one cosine as above, replacing $2N$ in \eqref{phase} by $1$. The same strict monotonicity in $\lambda$ shows that this root is the minimum.
\end{proof}

\subsection{Inverse design and the gain from subdivision}
For a deadline $T$ test $\lambda_* = L^2\log(1/\epsilon)/(DT)$. At or above $\beta h$ no finite binary design works. Below it take the least $N$ with right side of \eqref{phase} at $\lambda_*$ at least its left side. Strict concavity makes the right side increase in $N$, with limit $p^2 h/s$, so $\lambda_N\uparrow\beta h$. The limiting value corresponds to uniform diluted loading.

The rate approaches this limit with a quadratic penalty. Put $m=\beta h$ and $r=2N$. For all loadings,
\[
 \left|\lambda_N-m+\frac{m^2(1-h)^2}{3r^2}\right|
 \le \frac{2m^3}{9r^4}.
\]
The same estimate holds for the end patch with $r=1$. Thus moving a single patch from the endpoint to the center divides the leading term of the penalty by four. Dividing the centered patch into the optimal array of $N$ patches reduces that term by a further factor of $N^2$ (Figure~\ref{fig:layout}).

To prove the estimate, write $\lambda$ for the corresponding root and put
\[
 a=\lambda(1-h),\qquad b=(\beta-\lambda)h,\qquad
 z=rs\tan\frac{s(1-h)}r=rp\tanh\frac{ph}r.
\]
The equality for $z$ is the matching equation. The gap between $a$ and $b$ is exactly the loss $m-\lambda$. The elementary bounds
\[
 x+\frac{x^3}{3}\le\tan x\le x+\frac{x\tan^2 x}{3},\qquad
 y-\frac{y^3}{3}\le\tanh y\le y-\frac{y\tanh^2 y}{3}
\]
hold for $0<x<\pi/2$ and $y>0$. Indeed $\tan x-x$ and $y-\tanh y$ are the integrals of $\tan^2$ and $\tanh^2$ from zero. Bound each integrand using the tangent at zero and the chord to the endpoint, by convexity of $\tan$ and concavity of $\tanh$. Rescaling gives
\[
 (1-h)a^2\le 3r^2(z-a)\le(1-h)z^2,\qquad
 hz^2\le 3r^2(b-z)\le hb^2 .
\]
Thus $a\le z\le b$, and addition gives $a^2\le 3r^2(b-a)\le b^2$. Since $a\le m(1-h)\le b\le m$, the error in the displayed approximation is at most
$(b^2-a^2)/(3r^2)\le 2m^3/(9r^4)$.

\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{layout.pdf}
\caption{Coverage is fixed at $5\%$. The illustrative choices $L=100\,\mu\mathrm m$ and $D=368\,\mu\mathrm m^2/\mathrm s$ convert the local rate $k$ to $\beta=2kL^2/D$. Left, catalyst locations at the same local loading. Right, the exact worst-case time \eqref{time} for each layout, relative to the diluted lower bound. Each layout is fixed before varying the initial difference.}
\label{fig:layout}
\end{figure}
\subsection{Subdivision in any dimension}\label{subdivide}
The one-dimensional proof uses angles, but the quadratic dependence on cell size comes from a Poincaré inequality. Consider the mobile system
\[
 u_t=\operatorname{diag}(D_i\Delta_N)u-\ind_E L u
\]
on $\Omega$ with reflecting boundary. Here $L$ now denotes a nonzero symmetric positive semidefinite reaction matrix. Let $\beta_*$ be its smallest positive eigenvalue, $D_*=\min_i D_i>0$ and $\lambda_1^N$ the first nonzero eigenvalue of $-\Delta_N$.

Partition the domain into cells satisfying $\|v-\bar v_{\rm cell}\|_{2,\rm cell}\le\ell\|\nabla v\|_{2,\rm cell}$ and give every cell the same catalytic fraction $h$. Write $\lambda(E)$ for the spectral bottom orthogonal to the constant kernel of $L$. For the constant potential $hL$ denote this bottom by $\lambda_{\rm hom}$. Then
\[
 0\le\lambda_{\rm hom}-\lambda(E)\le
 2\|L\|^2\ell^2/D_*
\]
provided $h\beta_*\le D_*\lambda_1^N/2$.

Indeed the constant trial vector gives $\lambda(E)\le h\beta_*=\lambda_{\rm hom}$. For a unit test field $v$ write $v_c$ for its cell averages. Since the cell discrepancy integrates to zero,
\[
 \left|\int(\ind_E-h)v^\top Lv\dd\right|
 \le\|L\|\|v-v_c\|_2\|v+v_c\|_2
 \le2\|L\|\ell\|\nabla v\|_2 .
\]
Half the diffusion absorbs this term up to the displayed error by completing the square. The remaining half with potential $hL$ has bottom $h\beta_*$ by the mean and mean-zero decomposition. This proves the estimate for every $\ell$ under the stated condition. For scalar potentials the constant mode already minimizes the homogenized form for any loading, so the estimate holds without a restriction. Cell balance matters. A dense collection of tiny patches can make every point close to catalyst while leaving almost all the catalyst on one side of the vessel.
\section[Fixed initial profiles]{Worst-case relaxation for a fixed initial profile}\label{projection}
Every fixed patch of positive volume gives exponential recovery. How can the worst error over such layouts decay only algebraically? A smaller patch gives a slower mode, but a preparation with the correct mean in each pool excites that mode more weakly. The balance between these effects determines the error at a given observation time. In the shrinking-patch example of Section~\ref{emerging}, the constant initial imbalance failed the uniformity test while the cosine passed it. We now ask how fast the error decays for profiles that pass. At each observation time we take the supremum over layouts, keeping each layout fixed throughout its run.

Return to the original smooth domain and physical time. With diffusivities $D_A,D_B>0$ and exchange coefficients $k_+,k_->0$ on $E$, the equations with reflecting boundaries are
\[
 a_t=D_A\Delta a-\ind_E(k_+a-k_-b),\qquad
 b_t=D_B\Delta b+\ind_E(k_+a-k_-b).
\]
For this unequal-rate system we redefine $\beta$ and $p$ by
\[
 \beta=k_++k_-,\quad p=k_+/\beta,\quad
 w=(\sqrt p,-\sqrt{1-p}),\quad w_\perp=(\sqrt{1-p},\sqrt p).
\]
Here $\beta$ has units of inverse time. The weights $\sqrt p$ and $\sqrt{1-p}$ make the exchange operator symmetric. For total mean $M=\av{a+b}$ define the scaled deviation
\[
 F=(\sqrt p\,[a-(1-p)M],\,\sqrt{1-p}\,[b-pM]).
\]
Substitution gives $F_t=-H_EF$ with
\[
 H_E=A+\beta\ind_E ww^\top,\qquad A=\operatorname{diag}(-D_A\Delta_N,-D_B\Delta_N).
\]
The conserved constant $w_\perp$ is orthogonal to $F$. Use the vector $L^2$ norm in these coordinates. A fixed nonzero mean along $w$ prevents uniform recovery as $|E|\to0$ by the charge bound. Here and below $|E|$ denotes normalized volume.

For an initial deviation $f=F(0)$ with zero mean in each component, let $G$ be the inverse of $A$ on this mean-zero space. The field $Gf$ has a simple interpretation. Its components are the time integrals of the deviations that would remain under diffusion alone, since $Gf=\int_0^\infty e^{-tA}f\,dt$ on the mean-zero space. Projecting along $w$ measures the accumulated imbalance available to drive exchange.

We state the two-species consequence first. Theorem~\ref{multi} below proves it as a special case.
\begin{cor}[Two mobile species]\label{envelope}
Fix bounded $f=F(0)$ with both component means zero. Set $\psi_r=w\cdot G^r f$. If $j$ is the first positive integer with $\psi_j\not\equiv0$, then
\begin{equation}\label{limit}
 \lim_{t\to\infty}t^j\sup_{E:\,|E|>0}\|e^{-tH_E}f\|_2
 = (j/e)^j\|\psi_j\|_\infty .
\end{equation}
All sets are measurable and held fixed throughout each evolution. For unequal diffusivities and $f\ne0$, $j$ is one or two. For equal diffusivities, cancellation of $\psi_1$ gives pure heat evolution.
\end{cor}

\paragraph{Which patch size leaves the largest error?}
For a small patch of volume $h$ near $x$, the slow mode decays at rate approximately $\beta h$. The projection calculation below gives a leading amplitude of $(\beta h)^j|\psi_j(x)|$ as the patch shrinks to $x$. A smaller patch slows the decay but also reduces this amplitude. Putting $\tau=ht$ in the leading term gives
\[
 \max_{h>0}(\beta h)^j e^{-\beta ht}
 =t^{-j}\max_{\tau>0}(\tau\beta)^j e^{-\tau\beta}
 =(j/e)^j t^{-j}.
\]
The maximum occurs at $\tau=j/\beta$, suggesting a patch of volume $h=j/(\beta t)$ near a maximum of $|\psi_j|$. The proof must still bound the error uniformly over all shapes.

The condition $\psi_1=0$ says that the time integral of the exchange imbalance under free diffusion vanishes at each site. For equal diffusivities the imbalance then vanishes at every instant. For unequal diffusivities it can change sign over time. Its first time moment is $\psi_2$, since $G^2 f=\int_0^\infty s e^{-sA}f\,ds$.

\subsection{How many decay orders can shrinking supports produce?}\label{many}
The averaged Schur complement $\mathsf{S}$ in Section~\ref{gap} measures the cost of a mobile perturbation after local adjustment. The spaces $\mathcal{T}_{\mathcal C}$ in Section~\ref{emerging} identify the additional conservation laws when reaction regions disappear. How strongly does a fixed initial profile excite each slow direction? We answer this for a common patch carrying a constant symmetric reaction matrix on mobile species.

For example, linearize detailed-balanced reversible pairs at a constant positive equilibrium $q$ in coordinates $v_i=(u_i-q_i)/\sqrt{q_i}$. With $Q=\operatorname{diag}(q_i)$, differentiation of each forward-minus-reverse flux gives the nonnegative loss matrix
\[
 L=\sum_{\rm pairs} J_e(Q^{-1/2}\nu_e)(Q^{-1/2}\nu_e)^\top
\]
where $J_e$ is the one-way equilibrium flux on the patch. Here all perturbed coordinates diffuse and the layout is static. A dynamic immobile pool cannot in general be eliminated by this linearization.

Let $A=\operatorname{diag}(-D_i\Delta_N)$ with $D_i>0$, let $L$ be any fixed nonzero symmetric nonnegative matrix, and put $H_E=A+\ind_E L$. Write $P$ for projection onto $V=\operatorname{ran}L$, $G$ for the componentwise mean-zero inverse of $A$, and $P_\beta$ for the spectral projections of $L$ at its distinct positive eigenvalues.

\begin{thm}[Diffusivity groups and exact relaxation orders]\label{multi}
Let $f$ be bounded with all component means zero. Group coordinates by the $r$ distinct diffusivities and denote the group projections by $I_\alpha$. If $PI_\alpha f=0$ for every group, all layouts give pure heat evolution. Otherwise the first $j\ge1$ with $\Psi_j=PG^j f\ne0$ satisfies $j\le r$, and
\[
 \lim_{t\to\infty}t^j\sup_{|E|>0}\|e^{-tH_E}f\|_2
 =\max_{\tau\ge0,\ x\in\overline\Omega}
 \left(\sum_{\beta>0}(\tau\beta)^{2j}e^{-2\tau\beta}
             |P_\beta\Psi_j(x)|^2\right)^{1/2}.
\]
All orders up to $r$ are attained among rank-one matrices and preparations.
\end{thm}
\begin{proof}
The scalar inverse Neumann Laplacian is injective on zero means. Thus $\Psi_k=0$ exactly when $\sum_\alpha D_\alpha^{-k}PI_\alpha f=0$, with $D_\alpha$ the common diffusivity of that group. For $1\le k\le r$ the coefficient matrix is Vandermonde times an invertible diagonal. Vanishing through $r$ gives the group condition, preserved by heat flow. Conversely for $L=ww^\top$ with $w$ nonzero on every group, choose a common nonconstant Neumann eigenfunction and group amplitudes killing the first $j-1$ rows but not row $j$. This is possible by row independence. For example diffusivities $(1,2,4)$ and equal entries in $w$ give order three for amplitudes $(1,-6,8)$.

Work orthogonally to the constant kernel of $L$. With $h=|E|$, min--max gives $m=\dim V$ eigenvalues at most $h\|L\|$ by testing constants in $V$, and the next at least $\nu=\lambda_1^N\min D_i$ by removing them. The resolvent is compact by Rellich. On $h\ge h_0>0$ there is a common positive spectral floor. Otherwise normalized modes of vanishing energy approach unit constants in $V$ by Poincar\'e, incompatible with vanishing patch energy.

For small $h$ write the orthonormal slow modes as $\phi_i=c_i+v_i$ with $c_i\in V$ constant and $v_i$ of zero means. Since $\|v_i\|_{H^1}=O(\sqrt h)$, the family $v_i/\sqrt h$ is relatively compact in $L^2(\Omega)$ by Rellich's theorem. Its squares are therefore uniformly integrable. Cauchy--Schwarz now gives
\[
 \int_E|v_i|\dd\le h\,\|v_i/\sqrt h\|_{L^2(E)}=o(h)
\]
uniformly over patches of volume $h$. The integrated equation is
$(\lambda_i/h)c_i=L c_i+o(1)$.
Along every sequence $h\to0$ pass to a subsequence with the $c_i$ converging to an orthonormal eigenbasis $d_i$ of $V$, with $\lambda_i/h\to\beta_i>0$. No choice of basis within a repeated eigenspace will enter the answer.

The fields $G^k f$ are continuous by Neumann regularity \cite{elliptic}. For $k\ge1$, pair $AG^k f=G^{k-1}f$ with $\phi_i$ and use $A\phi_i=\lambda_i\phi_i-\ind_E L\phi_i$. The constant part $c_i$ pairs to zero with $G^k f$, and $L\phi_i$ lies in $V$. Hence
\[
 \langle G^{k-1} f,\phi_i\rangle_{L^2}
 =\lambda_i\langle G^k f,v_i\rangle_{L^2}
 -\int_E\Psi_k\cdot L\phi_i\dd .
\]
For $k<j$ the patch term vanishes. Iterating up to $j$ gives
\[
 \langle f,\phi_i\rangle_{L^2}
 =\lambda_i^j\langle G^j f,v_i\rangle_{L^2}
 -\lambda_i^{j-1}\int_E \Psi_j\cdot L\phi_i\dd
 =-\lambda_i^j\left(d_i\cdot\frac1h\int_E\Psi_j\dd+o(1)\right).
\]
Here the small-set estimate controls the $v_i$ contribution. For $t\to\infty$ pass further to $th\to\tau\in[0,\infty]$. The fast part is exponentially small. For finite $\tau$ the scaled slow norm is, up to $o(1)$, the norm of the average over $E$ of $(\tau L)^j e^{-\tau L}\Psi_j$. For infinite $\tau$ it tends to zero. The triangle inequality proves the upper bound for any sequence of layouts. The maximum exists by continuity and decay at infinity. For the reverse bound take balls about a maximizing point intersected with the domain, of measure $\tau/t$ for an optimizing $\tau>0$. Continuity gives the required limiting average. The subsequence argument gives the same norm on every subsequence.
\end{proof}

Different slow directions must use the same patch volume. Consequently one must maximize \emph{after} combining the modes. A single positive eigenvalue gives $(j/e)^j\|\Psi_j\|_\infty$. For the two-species exchange above, $P=ww^\top$ and $\Psi_j=w\psi_j$. This proves Corollary~\ref{envelope}. The first projection cancels exactly when $\sqrt p\, f_A/D_A=\sqrt{1-p}\,f_B/D_B$. For distinct diffusivities and nonzero data the second then survives. For equal diffusivities the cancellation persists under heat flow.

\subsection{Sensitivity and symmetry}
In interval units take $D_A=1$, $D_B=2$, $p=1/2$, $\beta=2$, $e_1=\sqrt2\cos(\pi x)$ and
\[
 f^{(1)}=e_1(1,0),\qquad f^{(2)}=e_1(1,2).
\]
The respective limits are $1/(e\pi^2)$ and $2/(e^2\pi^4)$. Figure~\ref{fig:modes} compares both constants with the scaled slow-mode contributions for shrinking end patches $E=[0,h]$. Multiplying each field by $0.1$ around equilibrium $a=b=1$ puts both initial concentrations in $[0.6,1.4]$ and scales the limits by the same factor.

For $f^{(2)}+\delta f^{(1)}$ with fixed $\delta\ne0$, the first-order constant becomes $|\delta|/(e\pi^2)$. Triangle and reverse triangle inequalities bound the mixed envelope between the absolute difference and the sum of the two pure envelopes, with the first multiplied by $|\delta|$. Their leading terms balance near $t=2/(e\pi^2|\delta|)$, which estimates the crossover scale. Thus every fixed nonzero perturbation in this direction eventually restores the slower $t^{-1}$ decay.

\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{modes.pdf}
\caption{Scaled slow-mode contributions for $E=[0,h]$, observed at $t=j/(2h)$. The vertical axis shows the relative departure from the analytical limit in \eqref{limit} in parts per thousand. Symbols use 32 and 256 nonconstant cosines per field. The horizontal zero line indicates agreement with \eqref{limit}. At $h=1/8192$ the relative deviations in both panels are below $0.04$ parts per thousand. These are individual mode projections, not a numerical supremum over layouts.}
\label{fig:modes}
\end{figure}

For the scalar equation of Section~\ref{placement} with $z_0=\cos(\pi x)/2$, the same one-component proof gives worst error asymptotic to $1/(2e\pi^2\tau)$. Yet every reflection-symmetric placement preserves antisymmetry, hence zero mean. Poincar\'e then gives the uniform bound $e^{-\pi^2\tau}\|z_0\|_2$ even for vanishing coverage. Every fixed positive layout already has exponential recovery. The powers in \eqref{limit} measure the effect of ranging over layouts.

\subsection{What survives nonlinear kinetics?}\label{nonlinear}
The leading shrinking-patch effect can be computed without linearizing the initial transient. Higher cancellations are more fragile. Keep the mobile setting of Theorem~\ref{multi}, but now take the full detailed-balanced field in the same scaled coordinates,
\[
 u_t=-Au+\ind_E R(u),\qquad R(u)=-Lu+N(u),\quad N(u)=O(|u|^2).
\]
Here $u$ denotes deviation, $R$ is smooth near zero and takes values in $V$ since each increment does. Assume a fixed continuous $f=u(0)$ of zero component means.

\begin{thm}[Nonlinear impulse]\label{impulse}
For sufficiently small $\delta=\|f\|_\infty$ all layouts give global solutions near equilibrium. Set
\[
 I(x)=\int_0^\infty R((e^{-sA}f)(x))\,ds .
\]
Then
\[
 \lim_{t\to\infty} t\sup_{|E|>0}\|u_E(t)\|_2
 =\max_{\tau\ge0,\ x\in\overline\Omega}|\tau e^{-\tau L}I(x)|.
\]
\end{thm}
For the linear field $R(u)=-Lu$, the impulse is $I=-LGf=-L\Psi_1$. The formula then gives the first-order limit in Theorem~\ref{multi}. Even when $L\Psi_1=0$, the integral of $N(e^{-sA}f)$ can be nonzero. In that case the nonlinear system recovers only at order $t^{-1}$ in the worst layout, as the example below illustrates.

\begin{proof}
Write $m=\av u\in V$, $v=u-m$, $h=|E|$ and $F(t)=e^{-tA}f$. All constants below are uniform in shape. Choose $p>\max(1,\dim\Omega/2)$, $\alpha=1/p$ and $\omega>0$ so that the mean-subtracted heat operator from $L^p$ to $L^\infty$ is bounded by
$k(t)=C(1+t^{-\dim\Omega/(2p)})\exp(-2\omega t)$.
This follows from short-time smoothing and the Neumann gap. Also $\|F(t)\|_\infty\le C\delta\exp(-2\omega t)$, so $I$ is continuous.

First consider small $h$. Until exit from a small fixed ball of radius $\eta$, the mean-subtracted Duhamel formula gives, with $w=\|v\|_\infty$,
\[
 w(t)\le C\delta e^{-2\omega t}
 +h^\alpha\int_0^t k(t-s)(|m(s)|+w(s))\,ds ,
\]
absorbing a local Lipschitz constant into $k$. Fix $0<c<\min(\omega,\beta_*/2)$, where $\beta_*$ is the smallest positive eigenvalue of $L$, and on a finite time interval put $M=\sup_s e^{chs}|m(s)|$. Then
\[
 w(t)\le C\delta e^{-\omega t}+Ch^\alpha M e^{-cht}.
\]
Indeed convolution with $k$ preserves each exponential bound up to $\int k(s)e^{\omega s}ds$, so iteration is geometric for small $h$. The mean satisfies
\[
 m'=-hLm+h\av{-Lv+N(m+v)}_E ,
\]
where the subscript means average over the patch. The last average has norm at most $C(w+\eta |m|)$. Integrating against the decaying matrix exponential on $V$ gives
$M\le Ch\delta+C(h^\alpha+\eta)M$.
Choose $\eta$ and then $h$ small to absorb the last term. Taking $\delta$ small precludes exit and gives $M\le Ch\delta$ independently of the interval.

Substituting back into the mean-subtracted formula yields
\[
 \|v(t)-F(t)\|_\infty
 \le Ch^\alpha\delta(e^{-\omega t}+h e^{-cht}).
\]
Consequently the time integral of the error in replacing the last average in the mean equation by $\av{R(F)}_E$ is $O(h^\alpha\delta+h\delta^2)$. Indeed the linear error uses only $v-F$, and the nonlinear error is bounded by $C\|v-F\|_\infty+C|m|(|m|+\|F\|_\infty)$. Integrating the mean equation therefore gives, as $t\to\infty$, $h\to0$ with $ht$ bounded,
\[
 m(t)=h e^{-htL}\av I_E+o(h).
\]
To justify freezing the exponential at $t$, truncate the exponentially integrable input at a fixed time and use uniform convergence on the truncated interval. The same bounds show $tw(t)\to0$ for every sequence with $t\to\infty$ and $h\to0$, since $(ht)e^{-cht}$ is bounded. If also $ht\to\infty$ then $t|m(t)|\to0$.

For $h$ bounded below the linear semigroup decays uniformly on the subspace of functions with mean in $V$ by the spectral floor in Theorem~\ref{multi}. This holds in sup norm too. At time one it maps $L^2$ to $L^\infty$ uniformly by Duhamel and a finite chain of heat bounds $L^a\to L^b$ with $\dim\Omega(1/a-1/b)<2$. On each successive positive time interval use the previous norm bound from half its starting time, since multiplication by $\ind_E L$ is bounded on every $L^a$. The short-time sup norm bound follows by Gronwall. The nonlinear Duhamel term is bounded by convolution of this uniform exponential with $C\eta\|u\|_\infty$, so a further reduction of the initial size gives exponential decay and continuation here as well. Finally the same averaging and shrinking-ball argument as in Theorem~\ref{multi} proves the formula.
\end{proof}

\begin{example}[A quadratic reaction breaks linear cancellation]
For $2A\rightleftharpoons B$ at equal unit rates and equal diffusivities, linearize at $(1,1)$ and take $f=(g,2g)$ with small nonzero continuous mean-zero $g$. Heat preserves the linearized balance. But the exact reaction on the heat path is $(-2,1)(e^{sD\Delta_N}g)^2$, so $I$ is nonzero. The linear prediction is exponential for all layouts while the nonlinear worst error is of order $t^{-1}$. This example explains why a higher linear cancellation alone cannot justify a higher nonlinear order.
\end{example}
\section{Observability, geometry, and open questions}\label{open-questions}
Spatial memory affects both the equilibrium and the route to it. Persistent holes and local conservation laws determine what survives at each site. When a reaction patch shrinks, the pools it connects become nearly conserved separately. Even at fixed coverage, the location of the patch can change how fast the pools equilibrate.
\paragraph{Why a floor can fail.}
Theorems~\ref{siphon} and~\ref{six} answer different questions. For instance in Theorem~\ref{six}, with $a=x^2$ on the interval, the missing set $\{B,C,E\}$ is a siphon. No charge supported there can protect it. Setting the weights of $Y,Z,D$ to zero first forces the weight of $B$ to vanish and then those of $C,E$. This check explains why loss is allowed, but the distribution of $D-E$ explains why the solution actually loses $B$. If all initial fields are spatially constant, the same reaction equations reduce to a single well-mixed system. The distinction is between one local reaction history and a continuum of them.

\paragraph{What the mobile limit leaves undetermined.}
Rearranging the seeds in Example~\ref{core} can change the final support without changing either mobile limit. On a finite observation window the logistic formula and continuous dependence also make sufficiently small positive seeds indistinguishable from holes at any fixed precision. Yet if only a shrinking reaction region can correct a net imbalance, the imbalance itself gives a lower bound on the waiting time.

\paragraph{When geometry matters.}
The optimal array protects against the least favorable input at fixed coverage. For a known input, the slowest mode may never be excited. Reflection symmetry shows why the spectral gap alone can then give a misleading prediction.

\Needspace{14\baselineskip}
\paragraph{Open questions.}
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=3pt]
\item Which of the feasible faces in Theorem~\ref{siphon} can actually attract a positive solution? Does persistence follow for constant rates and uniformly positive data if no pointwise immobile invariants exist?
\item Can the common concentration bound be replaced by finite entropy, as in the fully mobile setting \cite{all}? An entropy cutoff coupling mobile and immobile concentrations can introduce spatial derivatives of the latter, which diffusion does not control.
\item When do the bulk and surface estimates in Section~\ref{gap} extend to attraction without a positive box? When the impulse in Theorem~\ref{impulse} vanishes, which nonlinear terms determine the next order?
\end{enumerate}
\clearpage\appendix
\section{Numerical and algebraic checks}\label{checks}
\begingroup\small
The following computations check signs, eigenvalue branches and normalizations. None of the proofs relies on numerical evidence.

\paragraph{Profiles and layouts.}
Figure~\ref{fig:memory} uses the unit interval, $d_A=d_B=\gamma=1$, $k=2$ and initially empty mobile pools. The first quarter is filled and the last quarter empty. Between them consecutive patches of length $2^{-j-1}$ have initial odds $c_0/(1-c_0)=e^{-4^j}$, $j\ge1$. The relative integrated error sums the logistic deficits, treating the tail beyond 25 as unfilled on the plotted window (absolute error at most $2^{-26}e^{90-4^{26}}$ before normalization). This illustrates one delay distribution. Example~\ref{core} chooses a distribution for each prescribed envelope.

In the placement problem, 80 transfer-matrix trials propagated $(u,u')$ from $(1,0)$ through the constant segments, solving for zero final derivative in $[0,\beta h]$ with $\beta h<\pi^2$ to isolate the first eigenvalue. At $h=0.05,0.15$, four heights and $N=1,2,4$, all 24 centered arrays agreed with \eqref{phase} within $3\times10^{-15}$ in the local run. All 56 matched translations or changes of widths or gaps reduced the eigenvalue. The bracket restriction belongs only to this check.

\paragraph{Projection check.}
In the constrained constant direction $w$ and the first $n$ normalized Neumann cosines per field we integrated the indicator matrix exactly over $[0,h]$. For the symmetric block matrix with diagonal blocks $\beta h,A_n$ and off-diagonal column $b$, solve
$\beta h-\lambda-b^\top(A_n-\lambda I)^{-1}b=0$.
Normalize $(1,-(A_n-\lambda I)^{-1}b)$ and test both prepared fields. At $h=1/8192$, $n=256$, $\lambda/(2h)=0.999939113$. The signed projections divided by $\lambda$ and $\lambda^2$ were $-0.10132369$ and $-0.00513318$, against limits $-1/\pi^2$ and $-1/(2\pi^4)$. At $n=32$ direct diagonalization gave opposite signs after perturbations $\delta=\pm10^{-3}$, and residual magnitude below $2\times10^{-13}$ for the exact equal-diffusion heat direction. Figure~\ref{fig:modes} plots the absolute projected amplitude multiplied by $t^j e^{-\lambda t}$, with the exponential included once.

\paragraph{Constant-rate extinction.}
For Theorem~\ref{six} we tested the scaled equations on the unit interval with $a=x^2$, $\kappa=1$, $K=L=12$ and $A=10^{-40}$. We used a cell-centered second difference with zero end fluxes and implicit backward differentiation (relative tolerance $10^{-8}$, absolute tolerance $2\cdot10^{-13}$). With 16 and 32 cells the scaled mean $\av b$, initially one, reached $9.095\cdot10^5$ and $9.086\cdot10^5$ at time 100. At time 1000 it had fallen to $2.445\cdot10^5$ and $2.458\cdot10^5$. The first two forward reactions can amplify $B$ early on. One molecule of $B$ produces two of $Y$, which can then consume two of $Z$ to produce four of $B$ while $E$ is available. This draws on the initial stock of $Z$. The initial surge explains why the comparison constant is chosen only after controlling a finite interval. A fixed mesh eventually fails to resolve the shrinking region. These checks do not certify asymptotic decay or an admissible parameter threshold.

\paragraph{Three diffusivities.}
In the example of Theorem~\ref{multi} use $f=\sqrt2\cos(\pi x)(1,-6,8)$ and $L=2ww^\top$, $w=(1,1,1)/\sqrt3$. The first three scalar weighted sums before normalization are $0,0,3/8$. For end patches of lengths $0.04,0.02,0.01$ at $t=3/(2h)$, the ratios of the scaled slow projection to the predicted third-order limit were $1.0111,1.0063,1.0034$ with 40 cosine modes including the constant. Adding $\tfrac12 vv^\top$, $v=(1,-1,0)/\sqrt2$, restores first order. At the optimizing scaled time the corresponding ratios were $0.9986,0.99997,1.00015$. The matrix elements were integrated exactly and the projections evaluated by the iterated identity to reduce cancellation.

\paragraph{Transient and algebraic controls.}
For the example with three immobile species in Section~\ref{boundary}, take $a_j=1/2,-1/2,1/4$ and $x=0,1/2,1$. A midpoint exponential step of length $0.01$ up to time two preserves the three different totals within $4.1\times10^{-14}$. This checks that the example samples distinct classes. The uniform-in-time assertion comes from Lemma~\ref{restart}. For the common-power bound in Theorem~\ref{rate}, the choices $x=(i/12)^2$, $y=(j/12)^2$ with $0\le i,j\le12$ and $1\le p\le6$ give 1,014 exact rational comparisons at $R=7/2$.

\par\endgroup
\clearpage\section{Guide to the formal results}
\label{scope}
The Lean 4.35.0 archive (\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-21-000126&version=1}{PALOMAR-2026-12-21-000126,~v1}) compares 30 statements in \texttt{SpatialMemory.Article}. The archive calls ordered cuts Theorem~5.4 (here~\ref{cuts}) and the grounded graph estimate Theorem~5.3 (here~\ref{rate}).

\begin{center}
\small
\begin{tabular}{@{}p{.105\linewidth}p{.425\linewidth}p{.41\linewidth}@{}}
\toprule
Section & Lean conclusions & Inputs or conventional arguments\\
\midrule
1 & Support invariance for mass-action siphons, mobile decay, catalyst moments and arbitrarily slow recovery. & Immobile species equations, energy identity and Poincaré. The catalyst example uses a box and a minorized heat kernel with integrable lag weights.\\[4pt]
2 & Selection, stationarity, entropy budget, seeding tests and the delay estimate. & Active lists, compatible witness, regularized chain rule, weak mass and heat comparisons.\\[4pt]
3 & Emerging-charge criterion on a box. The library extends the argument to uniformly integrable families. & Weak balances with integrable fluxes, compatibility, late lower tails and spatial control of concentrations or their square roots.\\[4pt]
4 & Restart, persistence equivalence, entropy test, spatial siphon alternative, exclusion of boundary laws and both extinction examples. & Fixed-start permanence for restart. Compact marks, limiting identities and loss tests for boundary laws. See below for the two constructions.\\[4pt]
5 & Order descent from \cond{Act} to \cond{Tail} for balanced layers, grounded cuts and rates, ordered cuts, the joint matrix criterion and trace estimates. & On each window the tested flux is spatially integrable at almost every time and its spatial integral is time integrable. Heat, energy and trace tests. Atomless vessel for matrix localization.\\[4pt]
6 & Extremal Neumann layouts, inverse design, array error and the variational bound for a finite partition. & Existence of a principal mode, norm identification, cell fractions and Poincaré estimates.\\[4pt]
7 & Fixed-profile envelope, grouped cancellation, slow-mode approximation, layout optimization and the nonlinear impulse limit. & Spectral and Poisson identities, compactness and semigroup estimates. The nonlinear limit uses bounds on fluctuations and the integrated forcing error.\\
\bottomrule
\end{tabular}
\end{center}

\small
\paragraph{Direct uniform estimate for Example~\ref{core}.} On the core $G$ of volume $g$ we have $c\ge c_*$. Write $X=1-a$, $Y=1-b$. In the damped Duhamel formula over one unit of time the two source averages use $(1-c)X$ and $(1-c)Y+cX$, respectively. Together with the initial term of weight $e^{-k}$ each defines a probability average. The heat kernel on lags between $1/2$ and $3/4$ gives the source part mass at least $m g$ on $G$, with $m>0$ independent of the endpoint. If $X\le M$ and $Y\le2M$ from time $s$ onward, these bounds improve by a common factor $1-c_*mg/2$ from $s+1$ onward. Iteration from $M=1$ gives exponential decay.

\paragraph{Two routes to extinction.}
For Theorem~\ref{counter}, the interval proof constructs the mild solution by Neumann approximation and a weighted contraction. It proves positivity, conservation, compatibility, activation and loss of the mobile species.

For Theorem~\ref{six} and Corollary~\ref{codim}, Lean proves global bounds and uniform convergence for a flow satisfying a supplied predicate $P$. The flow records the equations for the immobile species, positivity, regularity, mobile mass balance, a mean-free heat estimate and continuation. For a classical solution, $P$ must enforce the mobile equation and Neumann conditions, and one must establish \texttt{LocalTheory} for this $P$, including finite-time dependence at $A=0$. At zero amplitude the system is linear in $b,y$ once $e,c,z$ are known. Lean derives the initial slack, controls the five fluxes up to first contact and constructs a positive compatible equilibrium. The proof uses the quotient $c(2+a^kT)^2/(e+a)^{3k/4}$ to obtain an algebraic cutoff sufficient for the return estimate.

\newpage\paragraph{Weak tests and charges.}
Activation uses delayed heat comparisons and an upper mass bound on the first time unit. Removing the regularization gives the entropy budget. Padding by $r_i$ adds no error. Lean sums absolute coordinate errors. Normalizing whole lifts in the maximum norm is equivalent since the finitely many lift maps are bounded and their differences cancel. Each tested signed flux is spatially integrable a.e.\ in time with time-integrable mean on $[0,t]$ in Theorem~\ref{charges} and windows of length at most one in Corollary~\ref{vitali}. Each tolerance fixes the horizon before we bound the omitted volume.

\paragraph{Layered transfers.}
For each cutoff $0\le b_i\le r_i$, \texttt{WeakTruncation} bounds the change in active deficit by the integrated edge sum across $\{i:u_i<b_i\}$. In \texttt{descending\_orders} an active ground vertex may incur a deficit and inactive species may affect the flux. The mass-action model fixes $u_0=r_0$ and sets inactive concentrations to zero.

\paragraph{Preparation.}
The contributor directed the research. The main AI tools were Gemini Neon and GPT-6.3 Astra. OpenAI Codex assisted with mathematical development, numerical checks, Lean proofs and manuscript preparation. No independent review of the formal statements is claimed. The computations in Appendix~\ref{checks} are illustrative.

\end{document}